\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Effective bounds for irregular Diophantine quadruples over imaginary quadratic fields},
  pdfauthor={Bo He}
}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\newtheorem{priortheorem}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem*{conjecture}{Conjecture}
\newcommand{\proofstep}[1]{%
  \par\addvspace{6pt}\Needspace{2.8\baselineskip}%
  \noindent\textbf{#1.}\enspace\ignorespaces
}

\newcommand{\OK}{\mathcal O_K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\dd}{\mathrm d}
\newcommand{\Reg}{\mathcal R}

\title{Effective bounds for irregular Diophantine\\
quadruples over imaginary quadratic fields}
\author{Bo He$^{1,2}$\\[4pt]
\small $^{1}$\,Mathematisches Institut, Georg-August-Universit\"at G\"ottingen, Germany\\
\small $^{2}$\,Institute of Applied Mathematics, Aba Teachers University, Wenchuan, China\\[3pt]
\small \texttt{bo.he@mathematik.uni-goettingen.de}; \texttt{bhe@live.cn}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE \@title\par}
    \vspace{1em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
Let $K$ be an imaginary quadratic field and let $\OK$ be its ring of integers.
For every irregular Diophantine quadruple $\{a,b,c,d\}$ in $\OK$
with $|a|\le |b|\le |c|\le |d|$, we prove that
\mbox{$|c|<\exp(10^{100})$ and $|d|<\exp(10^{327})$}.
Consequently, only finitely many such quadruples occur as $K$
ranges over all imaginary quadratic fields.
\end{abstract}

\noindent{\small\textbf{2020 Mathematics Subject Classification.} 11D09, 11J86, 11R11.\par
\par}

\section{Introduction}

In Book IV of the \emph{Arithmetica}, Diophantus gave four rational
numbers $1/16$, $33/16$, $17/4$ and $105/16$ such that the product
of any two, increased by one, is a square. Fermat found the first
such quadruple of positive integers,
$\{1,3,8,120\}$~\cite[\S\,14.6]{DujellaNT}.
Euler~\cite[Problem~II]{Euler} showed how to extend any such pair of
positive integers to a quadruple. In 1969 Baker and
Davenport~\cite{BakerDavenport} proved that Fermat's quadruple is
the only one in positive integers containing $\{1,3,8\}$.

A set of $m$ distinct nonzero elements of an integral domain $R$
is called a \emph{Diophantine $m$-tuple} if $xy+1$ is a square
in $R$ for all distinct $x,y$ in the set. We allow zero as a square.
A Diophantine quadruple $\{a,b,c,d\}$ is \emph{regular} if
\[
 \Reg(a,b,c,d):=(a+b-c-d)^2-4(ab+1)(cd+1)=0,
\]
and \emph{irregular} otherwise. The polynomial $\Reg$ is symmetric.
Arkin, Hoggatt and Straus~\cite{Arkin} proved that every Diophantine
triple of positive integers has a regular extension. Dujella and
Peth\H{o}~\cite{DujellaPetho} conjectured that every Diophantine
quadruple of positive integers is regular and proved this for
quadruples containing $1$ and $3$.

The conjecture rules out Diophantine quintuples of positive integers.
Dujella~\cite{Dujella2004} proved their finiteness and the author,
Togb\'e and Ziegler~\cite{HeTAMS} proved their nonexistence in 2019.
The author and Togb\'e~\cite{HT} proved that every irregular
quadruple \mbox{$a<b<c<d$} satisfies $c<10^{338}$ and
$d<10^{10^{24}}$. Dujella and
Slijep\v{c}evi\'c~\cite{DujellaSlijepcevicEuler,DujellaSlijepcevicNonEuler}
lowered the bound for $c$ to $10^{99}$.
Two independent proofs of the regularity conjecture appeared
almost simultaneously in December~2026.
The author~\cite{HeTensor} used arithmetic tensor geometry.
Dujella, Kazalicki and Slijep\v{c}evi\'c~\cite[Theorem~1.1]{DKS}
used interpolation and moment determinants together with two
finite computations.

\begin{priortheorem}\label{integer-regularity}
Every Diophantine quadruple of positive integers is regular.
\end{priortheorem}

Let $K$ be an imaginary quadratic field with ring of integers $\OK$.
For Diophantine $m$-tuples in $\OK$, Ad\v{z}aga~\cite{Adzaga}
proved $m\le42$. Cipu and Fujita~\cite{CipuFujita,CipuFujita2026}
lowered this bound to $24$ and then $22$, and Franu\v{s}i\'c
and Pejkovi\'c~\cite{FranusicPejkovic} to $5$.
The following theorem is due to the author~\cite[Theorem~12.1]{HeFive}.

\begin{priortheorem}\label{imaginary-quintuple}
For every imaginary quadratic field $K$, $\OK$ contains no Diophantine quintuple.
\end{priortheorem}

We extend the finiteness theorem of the author and
Togb\'e~\cite{HT} to $\OK$, uniformly in $K$. Throughout we write
\mbox{$A=|a|\le B=|b|\le C=|c|\le D=|d|$}.

\begin{theorem}\label{main}
If $\{a,b,c,d\}$ is an irregular Diophantine quadruple in $\OK$, then
\[
 C<\exp(10^{100}).
\]
\end{theorem}

\Needspace{7\baselineskip}
\begin{corollary}\label{largest}
Under the hypotheses of Theorem~\ref{main} we have
\[
 D<\exp(10^{327}).
\]
Consequently, only finitely many irregular Diophantine quadruples
occur as $K$ ranges over all imaginary quadratic fields.
\end{corollary}

Fermat's quadruple $\{1,3,8,120\}$ belongs to every $\OK$.
For an irregular quadruple, choose a square root of $xy+1$ for
each of its six pairs $\{x,y\}$. By Theorem~\ref{integer-regularity},
at least one of $a$ and the six roots lies outside $\Q$ and
therefore generates $K$. This is the only use we make of
Theorem~\ref{integer-regularity}.

\begin{corollary}\label{fields}
Only finitely many imaginary quadratic fields $K$ admit an irregular
Diophantine quadruple in $\OK$. For every such field,
\[
 |\Delta_K|<\exp(10^{327}).
\]
\end{corollary}

The existence of quadruples with $xy+1$ replaced by $xy+z$ has
been studied in $\Z[i]$~\cite{DujellaGaussian},
$\Z[\sqrt{-2}]$~\cite{AbuMuriefah} and the ring of Eisenstein
integers~\cite{FranusicSoldo}. For $z=1$, the pair $\{1,3\}$
cannot be extended to a Diophantine quintuple in $\Z[\sqrt{-n}]$
for any positive integer $n$~\cite{FranusicPair,FranusicKreso}.
In $\Z[i]$ several families of Diophantine triples are known to admit
only regular extensions~\cite{AdzagaFilipinFranusic,Bayad,FranusicGaussian}.
In 2018 Gibbs~\cite[p.~3]{Gibbs} suggested that every Diophantine
quadruple in $\Z[\sqrt{-n}]$ is regular for every squarefree
positive integer $n$. For $n\equiv3\pmod4$ this ring has index
two in the ring of integers of $\Q(\sqrt{-n})$.

In proving Theorem~\ref{imaginary-quintuple}, the author used the
fifth element of a hypothetical quintuple to show that the four
elements of least modulus form a regular quadruple. For arbitrary
quadruples in $\OK$, regularity follows from~\cite[Lemma~3.6 and
Propositions~4.5 and~5.1]{HeFive} when $D<6\cdot10^{13}$.
We expect the same to hold for all $D$.

\begin{conjecture}
Every Diophantine quadruple in the ring of integers of an
imaginary quadratic field is regular.
\end{conjecture}

\Needspace{10\baselineskip}
\section{Outline of the proof}\label{sec:outline}

Suppose that $\{a,b,c,d\}$ is irregular and that
$C\ge\exp(10^{100})$. Write
\[
 r^2=ab+1,\quad s^2=ac+1,\quad t^2=bc+1,\qquad
 x^2=ad+1,\quad y^2=bd+1,\quad z^2=cd+1.
\]
Eliminating $d$ gives the simultaneous Pell equations
\[
 az^2-cx^2=a-c,\qquad bz^2-cy^2=b-c.
\]
Thus $z$ is a common term of two Pell sequences. For Pell equations
over imaginary quadratic fields see Fjellstedt~\cite{Fjellstedt}
and Jadrijevi\'c and Ziegler~\cite{JadrijevicZiegler}.

We use the explicit estimates of Section~\ref{sec:effective}.
Put $R=(\log(3C))^4$, so that $C>R^{4000}$. By
Lemma~\ref{effective-gap}, $D>100C$. We may therefore apply the
theorem of Baker and W\"ustholz~\cite{BW} to bound the indices
$j,k$ of $z$. On each orbit we take as origin a point at which the
first coordinate has least modulus, or one of its two neighbours.
For all these choices Lemma~\ref{effective-solve} gives
$|j|,|k|\le R$.

The difficulty is to show that the two indices cannot both be
small. Over the positive integers a lower bound of order
$\sqrt{c/b}$ need not grow with $c$. For instance, for an Euler
triple we have $c=a+b+2\sqrt{ab+1}<4b$. In this case the author and
Togb\'e~\cite{HT} combined congruences modulo $b$ and $c$. For non-Euler triples
they used higher powers of $c$ in the even case (Type~I) and
congruences involving the predecessor in the odd case (Type~II).
One obtains the predecessor by replacing $c$ by the smaller
regular extension and reordering the triple.

\Needspace{8\baselineskip}
Over $\OK$ the indices may have opposite signs, and the two
minima need not correspond to the same extension. To compare the
extensions, write
\[
 \binom{z}{x}=\begin{pmatrix}s&c\\a&s\end{pmatrix}^{\!j}
 \binom{w}{u},\qquad h=\frac{w^2-1}{c}.
\]
Then $u^2=ah+1$ and, by Lemma~\ref{square},
\[
 d\equiv h+j^2a+2jswu\pmod c.
\]
This holds for either sign and either parity of $j$. We compare
it with the corresponding congruence for the second orbit.

Suppose first that the triple is Euler. Choose $r,s,t$ so that
$c=a+b+2r$, $s=a+r$ and $t=b+r$. Apart from the case $h=a$
on the first orbit, we may take both origins at $(1,1)$
(Lemma~\ref{Eulerorigins}). The exception requires $a=\pm i$
and is excluded by the congruence modulo $c$ alone.
For the two origins at $(1,1)$ we have
$j^2a+2js\equiv k^2b+2kt\pmod c$.
Substituting $t=c-s$ and $b=a+c-2s$ gives
\[
 (j^2-k^2)a+2(k^2+j+k)s\equiv0\pmod c.
\]
If $A\le C/R^8$, the left-hand side has modulus less than $C$
and must vanish. Since $|s|/A\ge R^4/2$, both coefficients
vanish, giving the regular extension. For larger
$A$ we use the third pair $\{a,b\}$ to obtain a second congruence,
this time modulo $b$. The two congruences give two linear
relations among $a,b,r$. If they are independent, $r^2-ab=1$
gives $C\le 2\cdot10^4R^4$. If they are dependent, comparison
of the three indices gives $|s/c-1|<10^{-3}$, whereas $s+t=c$
and $|t|>0.44C$ (Proposition~\ref{effective-euler}).

For a non-Euler triple the choice of origins depends on $C/B$.
If $C\ge BR^3$, we choose a minimum or a neighbour on each orbit
so that both indices are even. The first coordinates of these
origins are congruent modulo $2c$. Lemma~\ref{effective-common}
shows that they are equal. Their common value $z_0$ gives a
predecessor $h=(z_0^2-1)/c$ with $|h|\le(1+4R^{-3})C$.

If $h=0$, comparison modulo $c^2$ gives
$\max\{|j|,|k|\}>C^{1/12}/10^6>R$. If $h$ is a distinct nonzero
regular extension, the congruence at the common origin gives
a linear relation among $a,b,c,h$. We combine this relation
with the regularity equation, passing when necessary to the other
regular extension of $\{a,b,h\}$. This gives $C<10^7R^{70}$,
a bound which holds also for a repeated entry
(Lemma~\ref{effective-typeII}). Finally, if $\{a,b,c,h\}$ is irregular,
the gap principle gives $\max\{B,|h|\}^3\le10C$. This estimate
together with the congruence at the common origin excludes this
case (Lemmas~\ref{effective-irreg-predecessor} and~\ref{effective-irreg-exclusion}).

It remains to consider non-Euler triples with $C<BR^3$.
Let $e$ be the regular extension of smaller modulus. By~\eqref{effective-small-general},
\mbox{$0<A|e|\le10C/B\le10R^3$}. With the signs chosen as in~\eqref{rootsreg},
put $q=rs-at$. Then $q^2=ae+1$ and
\[
 t^2-2qct+c^2=(a+e)c+1.
\]
This identity allows us to compare coefficients in the
congruences of Section~\ref{balanced}. Indeed, if $X^2-2qX+1$
is irreducible over $K$, Lemma~\ref{effective-rigidity} gives
\[
 c\mid Lt+R_0+R_1s,\quad
 \max\{|L|,|R_0|,|R_1|\}\le100R^5
 \quad\Longrightarrow\quad L=R_0=R_1=0.
\]
Comparing coefficients and then the growth of the two sequences
excludes the possible origins. The polynomial is reducible only
when $q=0$ and $K=\Q(i)$. In this case $C\le5$ if $a=\pm1$.
Otherwise $a=e=\pm i$, and an identity for Chebyshev polynomials
gives $C\le R^4$. Both bounds contradict $C>R^{4000}$.

\section{Regular extensions, Pell orbits, and uniform estimates}\label{sec:uniform}
Throughout, constants are absolute. For $u\in\OK$ we have
\begin{equation}\label{discrete}
 u\ne0\quad\Longrightarrow\quad |u|\ge1,
\end{equation}
since $|u|^2$ is a positive integer. A unit in $\OK$ has modulus one. In particular,
\begin{equation}\label{unit}
 w^2-u^2=1,\quad u,w\in\OK,\quad u\ne0
 \quad\Longrightarrow\quad w=0,\ u=\pm i.
\end{equation}
Indeed $w\pm u$ are units and the parallelogram identity gives $|w|^2+|u|^2=1$.

For a triple $\{a,b,c\}$ write
\[
 r^2=ab+1,\qquad s^2=ac+1,\qquad t^2=bc+1.
\]
Its two regular extensions (allowing zero and repeated entries) are
\begin{equation}\label{regext}
 e=a+b+c+2abc-2rst,\qquad e'=a+b+c+2abc+2rst.
\end{equation}
Their sum and product are
\begin{equation}\label{sumprod}
 e+e'=2(a+b+c+2abc),\qquad ee'=(a+b-c)^2-4(ab+1).
\end{equation}
We always choose signs so that $|e|\le|e'|$ when a regular extension of smaller modulus
is specified. The corresponding square roots for $e$ are
\begin{equation}\label{rootsreg}
 q=rs-at,\qquad u_*=bs-rt,\qquad z_*=cr-st,
\end{equation}
with $q^2=ae+1$, $u_*^2=be+1$, $z_*^2=ce+1$. Further identities used below are
\begin{align}
 b+c&=a+e+2qt, & t^2-2qct+c^2-(a+e)c-1&=0,\label{qconic}\\
 sz_*&=cq-t, & tz_*&=-cu_*-s,\notag\\
 2rz_*&=c+e-a-b, & t u_*&=-bz_*-r.\notag
\end{align}
These follow by substitution into \eqref{regext}--\eqref{rootsreg}. If $AB\to\infty$,
\eqref{sumprod} gives $|e|\ll C/(AB)$. If also $B/C\to0$, then
\begin{equation}\label{smalle}
 e=\frac{c}{4ab}(1+o(1)),\qquad e'=4abc(1+o(1)).
\end{equation}
Indeed the sum is $4abc(1+o(1))$, so the larger modulus is
$\gg ABC$. The product is $O(C^2)$ and is $c^2(1+O(B/C))$ when
$B/C\to0$. This proves both estimates uniformly in $K$.

We call the triple \emph{Euler} if one regular extension is zero.
By \eqref{sumprod} this means that $c=a+b+2r$ for some choice of $r$.
We allow a regular extension to coincide with an entry of the
triple when constructing auxiliary solutions.

\subsection{Uniform bounds for Pell indices}
\begin{lemma}[Uniform Pell index bound]\label{baker}
For $C$ sufficiently large, the two Pell representations of $d$ based at the pairs $a,c$
and $b,c$ can be chosen so that the maximum $J_{\mathrm{bal}}$ of their absolute indices satisfies
\[
 J_{\mathrm{bal}}\ll (\log(3C))^2\log\log(9C),\qquad
 \log D\ll (\log(3C))^3\log\log(9C).
\]
Changing each origin to a minimum of the modulus of its first coordinate, or then to an
adjacent term, increases the index bound by at most two. For each fixed bound on $C$,
there is a bound on $D$ independent of $K$.
\end{lemma}
\begin{proof}
Put $z^2=cd+1$. For $p=a,b$, put $u_p^2=pd+1$, $s_p^2=pc+1$. The equation
\begin{equation}\label{pell}
 pz^2-cu_p^2=p-c
\end{equation}
is preserved by the integral determinant-one matrix
\[
 M_p=\begin{pmatrix}s_p&c\\p&s_p\end{pmatrix}.
\]
Its action also preserves $z^2\equiv1\pmod c$ and $u_p^2\equiv1\pmod p$, for positive
and negative powers. Choose the root $\lambda_p=s_p+\sqrt{pc}$ of modulus $\rho_p>1$
(choosing the sign of $\sqrt{pc}$). For large $C$,
$\sqrt{|p|C}\le\rho_p\le3\sqrt{|p|C}$. Let
\[
 \alpha_p=z+\sqrt{c/p}\,u_p,\qquad
 \beta_p=z-\sqrt{c/p}\,u_p,
\]
where $\sqrt{c/p}=c/\sqrt{pc}$. Then $\alpha_p\beta_p=1-c/p$. Changing the sign of
$u_p$, take $|\alpha_p|\ge|\beta_p|$, so $|\alpha_p|\ge|z|$.
Put $\delta_p=|1-c/p|$ and take $j_p$ to be a nearest integer to
$\log(|\alpha_p|/\sqrt{\delta_p})/\log\rho_p$. Then $j_p\ge0$.
Shifting by $M_p^{-j_p}$ gives
\[
 \alpha_p=\alpha_{p,0}\lambda_p^{j_p},\qquad
 \beta_p=\beta_{p,0}\lambda_p^{-j_p},\qquad
 \sqrt{\frac{\delta_p}{\rho_p}}\le |\alpha_{p,0}|,|\beta_{p,0}|
 \le\sqrt{\delta_p\rho_p}.
\]
The shifted coordinates lie in $\OK$. Also $p\alpha_{p,0}$ is an algebraic integer, and
its conjugates have moduli $|p\alpha_{p,0}|$ or $|p\beta_{p,0}|$. Thus the absolute
logarithmic heights of $\alpha_{p,0}$ and $\lambda_p$ are $O(\log(3C))$, uniformly. All
the quantities lie in the auxiliary field $K_{\mathrm{aux}}=K(\sqrt{ac},\sqrt{bc})$ of degree at most eight.

\proofstep{The logarithmic form}Writing $j=j_a$, $k=j_b$, we have
\[
 \Gamma=\frac{\alpha_{a,0}}{\alpha_{b,0}}\lambda_a^j\lambda_b^{-k}-1
 =\frac{\beta_b-\beta_a}{\alpha_b}.
\]
This is nonzero, for equality of the two $\alpha_p$ would imply equality of the $\beta_p$ and then $a=b$. Also
\[
 |\Gamma|\le \frac{|1-c/a|+|1-c/b|}{|z|^2}\ll D^{-1}.
\]
For large $D$, the principal logarithm of $1+\Gamma$ is nonzero and of modulus
$O(D^{-1})$. Write $\Lambda=\log(1+\Gamma)$. It is a linear form in the logarithms of
$\alpha_{a,0}/\alpha_{b,0},\lambda_a,\lambda_b,-1$, with integer coefficients
$1,j,-k,2\xi$. The bound $|\xi|\ll j+k+1$
follows by comparing imaginary parts of the principal logarithms.
Factors equal to $1$ are omitted. The complex linear forms theorem of Baker and
W\"ustholz \cite{BW}, with degree at most eight and at most four logarithms, implies
\[
 \log D\ll (\log(3C))^3\log(J_{\mathrm{bal}}+2),\qquad J_{\mathrm{bal}}=\max(j,k,1).
\]

The logarithm of $-1$ contributes only a constant to the product of modified heights.
The height bound also controls the principal logarithms, since the degree is bounded.

Since $p\ne c$, we have $\delta_p\ge1/|p|\ge1/C$.
The balanced coefficient inequalities and $|\alpha_p|\ll\sqrt{CD}$
therefore give $J_{\mathrm{bal}}\ll1+\log D/\log(3C)$. Solving $J_{\mathrm{bal}}\ll(\log(3C))^2\log(J_{\mathrm{bal}}+2)$ proves the first assertion.

\proofstep{Passage to a minimum}At the balanced origin, the first coordinate at index $v$ is
\[
 z_v=\tfrac12(\alpha_{p,0}\lambda_p^v+\beta_{p,0}\lambda_p^{-v}).
\]
For $|v|\ge2$ its modulus is at least
$\sqrt{\delta_p}(\rho_p^{|v|-1/2}-\rho_p^{1/2-|v|})/2$, whereas
$|z_0|\le\sqrt{\delta_p\rho_p}$. For large $C$ the former exceeds the latter. Hence a
minimum lies within one step of the balanced origin.

\proofstep{Bounded triples}If $C$ is bounded, choose a common vertex of the triple such that both incident square
roots are nonzero. There is at most one pair with product $-1$ among three distinct
nonzero entries. The three entries and the three square roots have bounded integral
traces and norms, and hence range over finite sets. Hence the corresponding $p,c,s_p$ and the algebraic
units $\lambda_p=s_p+\sqrt{pc}$ range over finite sets. Indeed, $\lambda_p$ and
$\lambda_p^{-1}=s_p-\sqrt{pc}$ are algebraic integers. Each chosen Pell unit has
modulus different from one. Otherwise $s_p=(\lambda_p+\lambda_p^{-1})/2$ is a real
algebraic integer in $[-1,1]$, hence $0$ or $\pm1$, excluded by $s_p\ne0$ and $pc\ne0$.
Taking the larger modulus therefore gives a uniform lower bound greater than one within
this finite set. The balanced coefficient inequalities also show that
$p\alpha_{p,0}$ is an algebraic integer of bounded degree whose conjugates are uniformly
bounded. By Northcott's theorem it has only finitely many possibilities; since $p$ ranges
over a finite set, so does $\alpha_{p,0}$. The same argument now gives
$J_{\mathrm{bal}}=O(1+\log D)$ and $\log D=O(\log(J_{\mathrm{bal}}+2))$, with constants independent of the field.
This bounds $D$.
\end{proof}

\subsection{Analytic comparison of extensions}
\begin{lemma}[Analytic comparison and gap]\label{gap}
For any unbounded sequence of irregular quadruples with $C\to\infty$,
\[
 D/C\to\infty,\qquad D\gg A^2C^3.
\]
\end{lemma}
\begin{proof}
For a fixed Diophantine pair $v,w$ with $V=|v|\le W=|w|$ and $V$ large, select
$\omega^2=vw$ and the analytic square-root branches near $1$. For a nonzero extension
$p$ of the pair $\{v,w\}$, let
\[
 \Phi_{v,w}(p)=\sqrt{vp+1}\sqrt{wp+1}-p\sqrt{vw+1}
 =\omega\psi_{v,w}(1/p)+p(\omega-\sqrt{vw+1}),
\]
where $\phi_{v,w}(u)=\sqrt{(1+u/v)(1+u/w)}$ with $\phi_{v,w}(0)=1$, and
$\psi_{v,w}(u)=(\phi_{v,w}(u)-1)/u$ with $\psi_{v,w}(0)=\phi_{v,w}'(0)$. Choose the product of the
first two roots to be $p\omega\phi_{v,w}(1/p)$. This is possible since
their squares agree after multiplication. In particular $\Phi_{v,w}(p)\in\OK$.
Since
\[
 \phi_{v,w}''(u)=-\frac{(1/v-1/w)^2}{4\phi_{v,w}(u)^3},\qquad
 \psi_{v,w}'(u)=\int_0^1 x \phi_{v,w}''(xu)\,\dd x,
\]
we have $\sup_{|u|\le1}|\psi_{v,w}'(u)|\ll V^{-2}$. The square root of $vw+1$ is chosen as
$\omega\sqrt{1+1/(vw)}$. For two distinct nonzero extensions $p_1,p_2$, integration
along the segment from $1/p_1$ to $1/p_2$ yields
\begin{equation}\label{Fdiff}
 |\Phi_{v,w}(p_1)-\Phi_{v,w}(p_2)|\le
 K_0\left(\frac{|p_1-p_2|}{|p_1p_2|}\frac{\sqrt W}{V^{3/2}}\right)
 +(1+o(1))\frac{|p_1-p_2|}{2\sqrt{VW}},
\end{equation}
where $K_0$ is an absolute constant. The error in the second coefficient is uniform as $V\to\infty$.

If $\Phi_{v,w}(p_1)=\Phi_{v,w}(p_2)=\Phi_{v,w}$, the identities
\[
 2\sqrt{vw+1}\Phi_{v,w}=v+w-p_i+(1-\Phi_{v,w}^2)/p_i
\]
give $\Phi_{v,w}^2=p_1p_2+1$ on subtraction. Substitution then gives $2\sqrt{vw+1}\Phi_{v,w}=v+w-p_1-p_2$,
hence regularity. Thus for an irregular quadruple the left side in \eqref{Fdiff} is at
least one.

\proofstep{Separation of the two largest entries}Suppose $D/C$ stays bounded along a subsequence. Use the pair $v=c,w=d$ when $A\le0.9C$.
The first term tends to zero and the second is at most $0.95+o(1)$. Otherwise choose the
closest pair of the first three entries as $p_1,p_2$. Their distance is at most $\sqrt3
C$ (two of their arguments differ by at most $2\pi/3$), and the remaining entry has
modulus at least $0.9C$. Using it as $v$ and $d$ as $w$, the second term is at most
$\sqrt3/(2\sqrt{0.9})+o(1)<1$, again impossible. This proves $D/C\to\infty$.

\proofstep{The stronger gap}Use now $v=c,w=d,p_1=a,p_2=b$. The second term tends to zero, so the first must be
bounded below by a positive constant. Since $|a-b|\le2B$, this proves $D\gg A^2 C^3$.
\end{proof}

\section{Congruences for Pell orbits}\label{orbits}

For $p=a,b$ use the matrix $M_p$ of Lemma~\ref{baker}.
An integral solution $(w,u)$ on the orbit of the given root satisfies
\[
 w^2=ch+1,\qquad u^2=ph+1
\]
for the same $h\in\OK$, by \eqref{pell} and the preserved congruences.
We call $h$ the extension at that point. We use the term \emph{full minimum} when the index runs over all of
$\Z$, without restricting its parity. The first coordinate of
$M_p^j(w,u)^{\mathsf T}$ is
\[
 V_j=wT_j(s_p)+cuU_{j-1}(s_p).
\]
Here $T_j,U_{j-1}$ are the Chebyshev polynomials, with
$T_{-j}=T_j$, $U_{-j-1}=-U_{j-1}$ and $U_{-1}=0$.
An overall change of sign leaves the extension unchanged. Also,
conjugation by $\operatorname{diag}(1,-1)$ takes $M_p$ to $M_p^{-1}$.
Thus replacing $u$ by $-u$ reverses the signed index and preserves
the first coordinate. These two operations will account for all
choices of the initial signs.

\begin{lemma}[Minimum on a Pell orbit]\label{min}
Let $w$ have minimum modulus among the first coordinates on a
two-sided orbit. For large $C$ we have
\begin{equation}\label{minbd}
 (|s_p|-1)|w|^2\le C|p-c|,\qquad |w|\ll C^{3/4}.
\end{equation}
The corresponding signed index of the actual solution satisfies
the bound of Lemma~\ref{baker}, up to an additive constant.
\end{lemma}
\begin{proof}
Both Binet coefficients are nonzero, so a minimum exists.
Its two neighbours satisfy
\begin{equation}\label{neighbours}
 w_++w_-=2s_pw,\qquad w_+w_-=w^2+c(p-c),\qquad w_+-w_-=2cu.
\end{equation}
One has modulus at least $|s_p||w|$ and the other has modulus at
least $|w|$. This proves \eqref{minbd}. The assertion on the index
follows from the comparison with the balanced origin in
Lemma~\ref{baker}.
\end{proof}

\begin{lemma}[Congruences for signed indices]\label{square}
For every $j\in\Z$ the extension $d_j=(V_j^2-1)/c$ satisfies
\begin{equation}\label{squareone}
 d_j\equiv h+j^2p+2js_pwu\pmod c .
\end{equation}
For $(w,u)=(1,1)$ put $Z_j(v;x)=T_j(v)+xU_{j-1}(v)$,
so that $V_j=Z_j(s_p;c)$. In this case, with $X_j=jp+2s_p$,
\begin{equation}\label{squaretwo}
 d_j\equiv jX_j+cE_j\pmod{c^2},\qquad
 3E_j\equiv(j^2-1)X_j^2+4-j^2\pmod c ,
\end{equation}
where $E_j\in\OK$.
\end{lemma}
\begin{proof}
Write $T=T_j(s_p)$ and $U=U_{j-1}(s_p)$. The identity
$T^2-1=pcU^2$ gives
\[
 d_j=h+pw^2U^2+2wuTU+cu^2U^2.
\]
Modulo $c$ we have $U^2\equiv j^2$ and $TU\equiv js_p$, by the
recurrence and $s_p^2\equiv 1$. This proves \eqref{squareone}.
At the zero extension the exact expression is
$(p+c)U^2+U_{2j-1}(s_p)$. Put $\tau_p=s_p^2-1=pc$. The first two terms are
\[
 U^2\equiv j^2+\frac{j^2(j^2-1)}3 \tau_p,\qquad
 U_{2j-1}(s_p)\equiv
 s_p\left(2j+\frac{4j(j^2-1)}3\tau_p\right)\pmod{\tau_p^2}.
\]
For example, use $2\tau_p U^2=T_{2j}(s_p)-1$ and
$T_{2j}'=2jU_{2j-1}$. The coefficients of $T_{2j}$ at $\tau_p$ and $\tau_p^2$
are $2j^2$ and $2j^2(j^2-1)/3$, as follows from
$T_{2j}(s_p)=T_j(1+2\tau_p)$ and the Chebyshev differential equation.
All displayed coefficients are integers. Thus we can take
\[
 E_j=j^2+\frac{j^2(j^2-1)}3p^2+\frac{4j(j^2-1)}3ps_p.
\]
Reducing $3E_j$ modulo $c$ gives \eqref{squaretwo}.
\end{proof}

\subsection{Type I lower bounds for the indices}

The comparison of two orbits uses the order-$c^2$ congruence
\eqref{squaretwo}, which is valid for signed indices and treats both
parities. The following bound applies to all choices of the signed
indices.

\begin{proposition}[Type I index bound]\label{typeI}
Suppose that an irregular quadruple has
\[
 cd+1=Z_j(s;c)^2=Z_k(t;c)^2,\qquad J_{\mathrm{orb}}=\max(|j|,|k|).
\]
If $B\le C^{5/6}$ or $A\ll C^{1/6}$, then $J_{\mathrm{orb}}\gg C^{1/12}$.
In particular this estimate holds for every non-Euler triple
with these two zero origins.
\end{proposition}
\begin{proof}
Assume along a sequence that $C\to\infty$ and $J_{\mathrm{orb}}=o(C^{1/12})$.
Both indices are nonzero. Put
\[
 X=ja+2s,\qquad Y=kb+2t,\qquad P=j^2-k^2.
\]
Applying \eqref{squaretwo} twice gives an $L\in\OK$ with
\begin{equation}\label{typeIbasic}
 jX-kY=Lc,\qquad 3L\equiv P+X^2-Y^2\pmod c,\qquad |L|\ll J_{\mathrm{orb}}^2.
\end{equation}
Here the terms $j^2X^2$ and $k^2Y^2$ cancel modulo $c$.
\proofstep{Case 1. $B\le C^{5/6}$}We have
$|Lc|\ll J_{\mathrm{orb}}^2B+J_{\mathrm{orb}}\sqrt{BC}=o(C)$, so $L=0$.
Putting $I=j^2a-k^2b$ and multiplying $I+2(js-kt)=0$ by
$js+kt$ gives
\[
 I(2c+js+kt)=2(k^2-j^2).
\]
The second factor on the left has modulus asymptotic to $2C$.
Thus $I=0$ and $j^2=k^2$, contradicting $a\ne b$.

\proofstep{Case 2. $A\ll C^{1/6}$}Multiplying the congruence in
\eqref{typeIbasic} by $k^2$ eliminates $Y$ and gives
\[
 3k^2L\equiv P\bigl(k^2-j^2a^2-4jas-4\bigr)\pmod c.
\]
The difference has modulus
$O(J_{\mathrm{orb}}^4+J_{\mathrm{orb}}^4A^2+J_{\mathrm{orb}}^3A\sqrt{AC})=o(C)$, so this is an equality.
If $P\ne0$, its right side has modulus $\gg |j|A|s|\gg\sqrt C$.
Indeed $|j|A/|s|=o(1)$ and $J_{\mathrm{orb}}^2=o(\sqrt C)$.
The left side is $O(J_{\mathrm{orb}}^4)=o(\sqrt C)$.

It remains that $k=\sigma j$, $\sigma=\pm1$, and $L=0$.
Factoring $s^2-t^2=c(a-b)$ in $jX=kY$ and using $a\ne b$ gives
$j(s+\sigma t)=-2c$. Hence
\[
 b=a+\frac{4s}{j}+\frac{4c}{j^2},\qquad
 (jr-ja-2s)(jr+ja+2s)=j^2-4.
\]
If the product is nonzero, each factor has modulus at most
$J_{\mathrm{orb}}^2+4$, which contradicts $|ja+2s|\gg\sqrt C$.

Suppose that the product is zero. Then $j=2\epsilon$ with
$\epsilon=\pm1$. From $j(s+\sigma t)=-2c$ and the expression
for $b$ above we obtain
\[
 b=a+2\epsilon s+c.
\]
Put
\[
 r'=-a-\epsilon s.
\]
Since $s^2=ac+1$, a direct calculation gives
\[
 (r')^2=a^2+2\epsilon as+s^2
       =a(a+2\epsilon s+c)+1=ab+1.
\]
Moreover,
\[
 a+b+2r'=c.
\]
Thus the triple is Euler, with the associated square roots
\[
 s'=a+r'=-\epsilon s,\qquad
 t'=b+r'=c+\epsilon s,
\]
and
\[
 s't'=cr'-1.
\]
For the original Pell orbit,
\[
 Z_{2\epsilon}(s;c)
 =2s^2-1+2\epsilon cs
 =1+2c(a+\epsilon s)=1-2cr'.
\]
The case $r'=0$ would give $ab=-1$, so $a,b$ are units and
$c=a+b$ is bounded, contrary to $C\to\infty$. Hence the resulting
extension is nonzero, and
\[
 d=\frac{Z_{2\epsilon}(s;c)^2-1}{c}
  =4r'(cr'-1)=4r's't'.
\]
This is the regular extension of the Euler triple, a contradiction.

Finally, if $B>C^{5/6}$ and the triple is non-Euler,
$1\le |e|\ll C/(AB)$ for the smaller regular extension.
This gives $A\ll C^{1/6}$.
\end{proof}

\section{Euler triples and three Pell orbits}\label{euler}

When $e=0$, choose the signs so that
\begin{equation}\label{Euler}
 c=a+b+2r,\qquad s=a+r,\qquad t=b+r,\qquad
 s+t=c,\qquad st=cr-1 .
\end{equation}
In particular $b=a+c-2s$ and $B\ge C/5$ for large $C$.
The two moduli $b,c$ are now comparable. We use both, together
with the third orbit belonging to $a,b$.

\begin{lemma}[Origins of the three Euler orbits]\label{Eulerorigins}
For large $C$ an irregular extension of an Euler triple admits
representations
\[
 z^2=cd+1=Z_k(t;c)^2,\qquad
 z^2=Z_j(s;c)^2\quad\text{or}\quad z^2=s^2T_j(s)^2,
\]
where the second alternative requires $a=\pm i$.
The indices $j,k$ satisfy Lemma~\ref{baker} up to an additive constant.
If $A\to\infty$, there is also a signed index $\ell$ with
$y^2=bd+1=Z_\ell(r;b)^2$; this index satisfies the same bound.
\end{lemma}
\begin{proof}
\proofstep{The orbit at $(b,c)$}At a full minimum of the $b,c$ orbit the extension $h$ is bounded,
by \eqref{minbd}. The cases $h=b$ and $h=c$ are impossible:
if $h=b$, then the second coordinate satisfies $u^2=b^2+1$,
so \eqref{unit} forces $b=\pm i$; if $h=c$, the first coordinate
satisfies $w^2=c^2+1$, so the same lemma forces $c=\pm i$.
Both contradict $C\to\infty$ and $B\ge C/5$.
For $h\ne0,a$ compare $\Phi_{b,c}(h)$ and $\Phi_{b,c}(a)$
as in Lemma~\ref{gap}. In \eqref{Fdiff} the first term
is $O(1/C)$, and the second is at most
$(A+O(1))(1+o(1))/(2\sqrt{BC})\le 1/2+o(1)$.
Thus $\Phi_{b,c}(h)=\Phi_{b,c}(a)$ by \eqref{discrete}. This would make $h$ a regular
extension. The two regular extensions are zero and $4rst$, the latter
of modulus $\asymp ABC$. Consequently only $0,a$ can occur at the
minimum. They belong to the same orbit up to signs, since
$M_b^{-1}(s,r)^{\mathsf T}=(-1,1)^{\mathsf T}$.
This proves the assertion for $k$.

\proofstep{The orbit at $(a,c)$}The representation just obtained gives $z\equiv\pm T_k(t)\pmod c$.
Since $t^2\equiv1\pmod c$, the possible residues are $\pm1,\pm t$.
Modulo $c$ the first row of any power of $M_a$ is $(T_v(s),0)$,
where $v$ is the signed exponent. As $s^2\equiv1\pmod c$ and
$t\equiv-s\pmod c$, shifting from the actual root $z$ to a full
minimum preserves the set of residues $\{\pm1,\pm s\}$.
A residue $\pm1$ gives the value $\pm1$, by \eqref{minbd}.
In the other case write $w=\pm s+\lambda c$.
If $\lambda=0$, then $h=a$ and $u^2=a^2+1$ forces $a=\pm i$ and
$u=0$ by \eqref{unit}. If $\lambda\ne0$, then
$C\le |s|+O(C^{3/4})$, whence $A/C,B/C\to1$ along any such
sequence. The minimum now gives a bounded $h$. We first exclude
$h=b$: in that case its first coordinate $w$ satisfies $w^2=t^2$.
But the minimum bound for the $a,c$ orbit gives
$(|s|-1)|w|^2\le C|a-c|$, hence $|w|^2=O(C)$ because
$|s|\asymp C$. On the other hand, $|t|^2=|bc+1|\asymp C^2$,
a contradiction. If $h=0$ there is nothing to prove. The case $h=c$ is also
impossible, since then the first coordinate satisfies $w^2=c^2+1$
and \eqref{unit} forces $c=\pm i$. Otherwise $h$ and $b$ are
distinct nonzero extensions of the pair $a,c$. The estimate
\eqref{Fdiff} has first term $O(C^{-1})$ and second term at most
$1/2+o(1)$, so $\Phi_{a,c}(h)=\Phi_{a,c}(b)$. This makes $h$ a regular extension
of $\{a,b,c\}$. Since the two regular extensions are $0$ and
$4rst$, and the latter has modulus $\asymp ABC$, boundedness of
$h$ leaves only $h=0$.

\proofstep{The orbit at $(a,b)$}If $A\to\infty$, use the square root of $bd+1$ supplied by the
$(b,c)$ representation, namely
\[
 y=T_k(t)+bU_{k-1}(t),\qquad y^2=bd+1.
\]
This is the second coordinate of $M_b^k(1,1)^{\mathsf T}$.
Choose any $x\in\OK$ with $x^2=ad+1$. The same $y$ is now the
first coordinate of the solution $(y,x)$ for the pair $(a,b)$,
since $ay^2-bx^2=a-b$. Write
\[
 M_{a,b}=\begin{pmatrix}r&b\\a&r\end{pmatrix}.
\]
Take a full minimum $(y_0,x_0)^{\mathsf T}=M_{a,b}^{q_0}(y,x)^{\mathsf T}$
for some signed integer $q_0$. By \eqref{minbd}, $|y_0|\ll B^{3/4}$.
The two congruences linking these orbits are
\[
 y\equiv T_k(t)\pmod b,\qquad
 y_0\equiv T_{q_0}(r)y\pmod b.
\]
Here the second congruence follows from the first row of
$M_{a,b}^{q_0}$, which is $(T_{q_0}(r),bU_{q_0-1}(r))$.
Since $t\equiv r\pmod b$ and $t^2\equiv r^2\equiv1\pmod b$,
each Chebyshev factor is congruent to $1$ or $r$ according to
its parity. Their product therefore gives
$y_0\equiv\pm1$ or $\pm r\pmod b$. If
$y_0\equiv\pm1\pmod b$, then $y_0=\pm1+\lambda b$ with
$|\lambda|\ll B^{-1/4}$, so $\lambda=0$ and $h=0$. Otherwise,
after an overall sign change, write
\[
 y_0=r-\lambda b,\qquad
 h=(y_0^2-1)/b=a-2\lambda r+\lambda^2b.
\]
We have $|\lambda|\le1+o(1)$, so $\lambda=0$ or $|\lambda|=1$.
The case $\lambda=0$ gives $h=a$, which is impossible by
\eqref{unit} since $A\to\infty$. For $\lambda=\pm1$ the second
coordinate is $\pm(r-\lambda a)$. This point is one step from a zero
origin, up to signs.

It remains to consider a unit with $\lambda^2\ne1$. Writing
$x_0^2=ah+1$ gives
\[
 x_0^2-(a-\lambda r)^2=1-\lambda^2,\qquad
 a-\lambda r=\frac{ry_0-1}{b}.
\]
The two factors of the first difference are nonzero algebraic
integers. Since $|1-\lambda^2|\le2$, each has modulus between one
and two, by \eqref{discrete}. Hence $a-\lambda r$ is bounded.
As $A\to\infty$, the identity $r^2=ab+1$ gives
$|r|\asymp\sqrt{AB}$. The second identity therefore yields
\[
 |y_0|\le\frac{2B+1}{|r|}\ll\sqrt{\frac BA},\qquad
 |h|=\frac{|y_0^2-1|}{B}\ll\frac1A+\frac1B=o(1).
\]
Since $h\in\OK$, we have $h=0$. This includes both the Gaussian
and Eisenstein units.

To bound $\ell$, apply the proof of Lemma~\ref{baker} with common
vertex $b$ and the other two vertices $a,c$. By \eqref{Euler},
$B\ge C/5$. With the common vertex of modulus $B$, the two other
moduli lie between $1$ and $5B$, and for either $p=a,c$ we have
\[
 |1-b/p|\ge\frac1{|p|}\ge\frac1{5B},\qquad
 \sqrt{|p|B}\le |\lambda_p|\le3\sqrt{|p|B},
\]
where $\lambda_p$ denotes the choice of larger modulus for the pair
$(p,b)$. These are the bounds used in the proof of Lemma~\ref{baker},
with the height estimates still $O(\log(3B))$ and the field degree
still at most eight. Thus the same proof bounds the index measured
from the full minimum. The preceding minimum analysis shows that
this origin is a zero origin or one step from a zero origin, up to
signs and reversal of the signed index. Consequently
$|\ell|\ll(\log(3C))^2\log\log(9C)$, as asserted.
\end{proof}

\begin{proposition}[Euler index bound]\label{Eulerbound}
For an irregular Euler extension with the representations of
Lemma~\ref{Eulerorigins}, put $J_{\mathrm{orb}}=\max(|j|,|k|)$. Then
\[
 C\ll J_{\mathrm{orb}}^4 .
\]
In particular $J_{\mathrm{orb}}^5\gg C\log C$ for large $C$.
\end{proposition}
\begin{proof}
Suppose that $J_{\mathrm{orb}}^4=o(C)$ along a sequence with $C\to\infty$.
In the repeated case of Lemma~\ref{Eulerorigins},
\eqref{squareone} gives
\[
 c\mid (j^2+1-k^2)a+2(k^2+k)s.
\]
Here $|s|\asymp\sqrt C$, $A=1$ and $J_{\mathrm{orb}}^2=o(\sqrt C)$.
The expression has modulus
$O(J_{\mathrm{orb}}^2(1+|s|))=o(C)$, so it must vanish. If $k(k+1)\ne0$,
dividing by $a$ gives
\[
 \frac{s}{a}=-\frac{j^2+1-k^2}{2k(k+1)}\in\Q.
\]
Since $a$ is a unit, $s/a\in\OK\cap\Q=\Z$; write $s=na$
with $n\in\Z$. From $s=a+r$ and $r^2=ab+1$ we obtain
\[
 r=(n-1)a,\qquad b=((n-1)^2+1)a,\qquad c=(n^2+1)a.
\]
The ordering $B\le C$ implies $(n-1)^2\le n^2$, hence $n\ge1$.
The vanishing expression, divided by $a$, is now
\[
 j^2+1-k^2+2n k(k+1)=0.
\]
For $k\notin\{0,-1\}$ its left side is at least
$j^2+(k+1)^2>0$, a contradiction. If $k=0$, it is $j^2+1$;
if $k=-1$, it is $j^2$. Thus the only remaining possibility is
$j=0,k=-1$, which gives $d=a$ and is excluded.

For two ordinary origins both indices are nonzero. Put
\[
 P=j^2-k^2,\qquad Q=k^2+j+k .
\]
The two values of $d$ modulo $c$ in \eqref{squareone} yield
\begin{equation}\label{Ec}
 Pa+2Qs=Lc,\qquad L\in\OK,\qquad |L|\ll J_{\mathrm{orb}}^2.
\end{equation}
If $P=0$, the relation $2Qs=Lc$, multiplied by $s$ and reduced
using $s^2=ac+1$, gives $c\mid2Q$. Since
$|2Q|=O(J_{\mathrm{orb}}^2)=o(C)=o(|c|)$, a nonzero quotient in this divisibility
would force $|2Q|\ge |c|$. Hence $Q=0$. The only pairs are
$(0,0)$ and $(-2,-2)$. The latter gives
$Z_{-2}(s;c)=1-2cr$ and $d=4rst$, a regular extension.
We can therefore assume $P\ne0$.
If $A$ stays bounded, \eqref{Ec} first gives $L=0$, then $Q=0$
because $|s|\asymp\sqrt C$ and $J_{\mathrm{orb}}^2=o(\sqrt C)$, and finally $P=0$.
We may pass to a subsequence with $A\to\infty$.

\proofstep{Growth of the three indices}
The first steps in the three orbits are $s\pm c$, $t\pm c$ and
$r\pm b$. They are nonzero for large $C$. Indeed, $s,t,r\ne0$ since
$|ac|,|bc|,|ab|\to\infty$. If $s=\pm c$, then
$c(c-a)=1$, so $c$ is a unit, a contradiction; similarly
$t=\pm c$ would make $c$ a unit. If $r=\pm b$, then
$b(b-a)=1$, so $b$ is a unit, contrary to $B\asymp C$.
Thus all six first coordinates are nonzero algebraic integers and
have modulus at least one. For a recurrence with $W_0=1$ and
$W_{i+1}=2vW_i-W_{i-1}$, this gives
\[
 |W_{\pm2}|\ge(2|v|-1)|W_{\pm1}|,
\]
and thereafter each step in either direction grows by a factor
between $2|v|-1$ and $2|v|+1$. The first steps are $O(C)$, while
$|s|,|t|,|r|\gg\sqrt C$ and $|s|,|t|,|r|\le C+1$. Consequently,
for each of the three orbits,
\[
 \log |W_i|=|i|\log|v|+O(|i|+\log C).
\]

If $J_{\mathrm{orb}}$ stays bounded, take fixed $j,k$ on a subsequence.
When $A/C\to0$, \eqref{Ec} gives $L=0$ and $|s|/A\to\infty$
gives $Q=P=0$. Otherwise pass to $A\asymp C$. Then $B\asymp C$,
$|s|=(1+o(1))\sqrt{AC}$ and $|t|=(1+o(1))\sqrt{BC}$.
The first steps on the two orbits at $c$ are $s\pm c$ and $t\pm c$;
two of them are $-t$ and $-s$. If $|s+c|\le C/2$, then
$|t|=|2c-(s+c)|\ge3C/2$, so
$|st|\ge(3/2+o(1))C\sqrt{AC}$. This contradicts
$|st|=|cr-1|\le C\sqrt{AB+1}+1\le(1+o(1))C\sqrt{AC}$.
The same argument, with $s$ and $t$ interchanged, excludes
$|t+c|\le C/2$. Hence all four first-step moduli are $\asymp C$,
and equality of the final moduli gives $|j|=|k|$. Thus $P=0$,
and the preceding argument gives $Q=0$. The only admissible pair is then
$(j,k)=(-2,-2)$, which yields the regular extension $d=4rst$.
This is again a contradiction.

We may now take $J_{\mathrm{orb}}\to\infty$. First, $|k|\to\infty$.
Otherwise a subsequence has bounded $k$, and the growth formula for
the $(b,c)$ orbit gives $\log|z|=O(\log C)$. The same formula
for the $(a,c)$ orbit, with $|s|\gg\sqrt C$, then forces $j$ to be
bounded, contradicting the already excluded bounded-$J_{\mathrm{orb}}$ case.
Since $B\asymp C$, $|y|\asymp |z|$. The growth formula for
$(b,c)$ gives
\[
 \log |z|=|k|\log |t|+O(|k|+\log C),
 \qquad \log|t|=\log C+O(1).
\]
As $|k|\to\infty$, it follows that
$\log|z|/\log C\to\infty$. Thus neither $j$ nor $\ell$ can remain
bounded, by the corresponding growth formula and the upper bounds
$|s|,|r|\le C+1$. For the third orbit, $\log|y|=\log|z|+O(1)$ because
$|y|\asymp|z|$. For all three indices, the error
$O(|i|+\log C)$ is now $o(|i|\log|v|)$, since
$|s|,|r|\gg\sqrt C$ and $|t|\asymp C$. Hence
\[
 \log|z|=|i|\log|v|(1+o(1)),
 \qquad (i,v)=(j,s),(k,t),(\ell,r).
\]
Here $|t|\asymp C$ and $\sqrt C\ll |r|,|s|\ll C$.
Consequently $|\ell|\asymp |j|\asymp |k|$.
In particular, $|\ell|\ll J_{\mathrm{orb}}$, so the coefficients
$U=k^2-\ell^2$ and $V=k^2+k-\ell$ below are both $O(J_{\mathrm{orb}}^2)$.
We have
\begin{equation}\label{ratioEuler}
 1-o(1)\le \frac{|j|}{|k|},\,\frac{|\ell|}{|k|}\le 2+o(1).
\end{equation}
Both ratios tend to one if $A\asymp C$.

\proofstep{Combining the moduli}
The same signed index can be used at both ends of a pair.
In fact, for $v^2=px+1$ the expression
\[
 \frac{Z_i(v;x)^2-1}{x}
       =(p+x)U_{i-1}(v)^2+U_{2i-1}(v)
\]
is symmetric in $p,x$. We are free to choose the signs of the
square roots on different orbits independently.
At $b$, comparison between the $b,c$ and $a,b$ orbits gives
\begin{equation}\label{Eb}
 Ua+2Vr=L_b b,\qquad
 U=k^2-\ell^2,\qquad V=k^2+k-\ell ,
\end{equation}
where $L_b\in\OK$ and $|L_b|\ll J_{\mathrm{orb}}^2$.
Indeed $d\equiv k^2c+2kt\equiv\ell^2a+2\ell r\pmod b$.
At $a$ the corresponding relation is
\[
 b(\ell^2-j^2)\equiv 2r(j^2+j-\ell)\pmod a .
\]
These are the signed versions of the multi-modulus congruences
in \cite[Section~5]{HT}. For example, putting $U_1=\ell^2-j^2$,
$U_2=\ell^2-k^2$, $V_1=2(j^2+j-\ell)$ and $V_2=2V$, we have
\[
 aV_1U_2+bV_2U_1\equiv rV_1V_2\pmod{ab}.
\]
This follows by expanding $(bU_1-rV_1)(aU_2-rV_2)$ and multiplying by $r$,
since $r^2\equiv1\pmod{ab}$. No coprimality of $a,b$ is required.

For the size estimate retain \eqref{Ec} and \eqref{Eb}.
After substituting \eqref{Euler}, both rows of
\[
 \begin{pmatrix}
  P+2Q-L&-L&2(Q-L)\\
  U&-L_b&2V
 \end{pmatrix}
\]
annihilate $(a,b,r)^{\mathsf T}$. If the rows are independent,
their cross product $w=(w_1,w_2,w_3)$ has coordinates in $\OK$ of
modulus $O(J_{\mathrm{orb}}^4)$, and $(a,b,r)=\theta w$ for some $\theta\in K$.
Now
\[
 1=r^2-ab=\theta^2(w_3^2-w_1w_2).
\]
It follows from \eqref{discrete} that $|\theta|\le1$.
Thus $C\le5B\ll J_{\mathrm{orb}}^4$, contrary to our assumption.

If the first row vanishes, then $P=Q=L=0$. Since $j,k\ne0$,
the equations $j^2=k^2$ and $k^2+j+k=0$ force
$j=k=-2$. This gives the regular extension
$Z_{-2}(s;c)=1-2cr$ and $d=4rst$, already excluded.
Thus the first row is nonzero. If the rows are dependent, their
first and third columns give
\[
 L=\frac{(P+2Q)V-UQ}{V-U},\qquad V-U=\ell^2+k-\ell .
\]
The denominator is nonzero for large $|k|$ by \eqref{ratioEuler}.
The numerator is $k^2(j^2+\ell^2)+O(J_{\mathrm{orb}}^3)$, so
\[
 \frac{L}{k^2}=1+\frac{j^2}{\ell^2}+o(1).
\]
Equation \eqref{Ec} rules out $A/C\to0$, as then $L/k^2\to0$.
We are left with $A\asymp C$, so both ratios in \eqref{ratioEuler}
tend to one. Hence $L/k^2\to2$, $P/k^2\to0$ and $Q/k^2\to1$.
By \eqref{Ec}, $s/c\to1$. This contradicts $t=c-s$ and
$|t|\asymp C$.
\end{proof}

\proofstep{A second-order identity}The two orbits at $c$ alone also give
a short second-order identity. With $X=ja+2s$, $Y=kb+2t$ and
$W=jk+j+k$, one has
\[
 jX-kY=(L-k^2-2k)c,\qquad kX-jY\equiv 2Ws\pmod c .
\]
Applying \eqref{typeIbasic} with the quotient $L-k^2-2k$ and using
$P(X^2-Y^2)=(jX-kY)^2-(kX-jY)^2$ yields
\[
 3PL\equiv P(P+3k^2+6k)-4W^2\pmod c .
\]
In particular, when $J_{\mathrm{orb}}^4=o(C)$ this congruence is an equality.
The calculation never cancels $P$ modulo $c$.

Proposition~\ref{Eulerbound} and Lemma~\ref{baker} exclude an
unbounded sequence of irregular Euler extensions.

\section{Descent through a common predecessor}\label{nonbal}

Suppose henceforth that a sequence of irregular non-Euler quadruples
has $C\to\infty$. Write
\[
 R_{\mathrm{q}}=(1+\log(3C))^4.
\]
By Lemma~\ref{baker} every index used below, even after a bounded
number of shifts, has modulus at most $R_{\mathrm{q}}$ for large $C$.
We say that a quantity is \emph{small} if it is $O(R_{\mathrm{q}}^v)$ for some
absolute $v$. Every small quantity is $o(C^\epsilon)$ for every
fixed $\epsilon>0$. If a nonzero polynomial of bounded degree has
small coefficients in $\OK$, every root is small by \eqref{discrete}
and the Cauchy root bound. We may first clear small integer denominators.
All asymptotic statements refer to this sequence or to a subsequence.

We treat first the range
\begin{equation}\label{separation}
 C\ge BR_{\mathrm{q}}^3.
\end{equation}

\begin{lemma}[Existence of a common predecessor]\label{common}
The two Pell orbits have origins with the same first coordinate $z_0$
from which the actual root $z$ is reached at even signed indices.
The common extension $h=(z_0^2-1)/c$ satisfies
$|h|\le(1+o(1))C$.
\end{lemma}
\begin{proof}
Fix a sign for $z$ on both orbits and take a full minimum $w$ on
each. If the index of $z$ from a minimum is odd, move to the
neighbour with smaller first coordinate in modulus; otherwise keep
the minimum. This changes the index by one precisely in the odd
case, so the selected origin reaches $z$ at an even signed index.
In the odd case, the product identity in \eqref{neighbours}
gives
\[
 \frac{w_+w_-}{c^2}
 =\frac{w^2}{c^2}+\frac{p-c}{c}
 =-1+o(1),
\]
since $|w|=O(C^{3/4})$ and $|p|\le B=o(C)$.
Consequently
\[
 \min\{|w_+|,|w_-|\}
 \le |w_+w_-|^{1/2}=(1+o(1))C.
\]
Thus in either parity the selected first coordinate has modulus
at most $(1+o(1))C$. The actual root $z$ is reached from each selected
origin at an even signed index. Since
\[
 M_p^2\equiv
 \begin{pmatrix}1&0\\2ps_p&1\end{pmatrix}\pmod{2c},
\]
and the matrix on the right is unipotent with square-zero
nilpotent part, for every $m\in\mathbb Z$ we have
\[
 M_p^{2m}\equiv
 \begin{pmatrix}1&0\\2mps_p&1\end{pmatrix}\pmod{2c}.
\]
In particular, its first row is $(1,0)$ modulo $2c$. Hence
$z\equiv v_a\pmod{2c}$ and $z\equiv v_b\pmod{2c}$, so
$v_a\equiv v_b\pmod{2c}$.

\proofstep{Equality of the selected first coordinates}Suppose that $v_a-v_b=2\xi c$ with $\xi\ne0$. Then $|\xi|=1$ eventually,
by integrality of $|\xi|^2$. The parallelogram identity gives
$v_a/c=\xi+o(1)$ and $v_b/c=-\xi+o(1)$. Neither selected point can
itself be a full minimum: such a minimum has modulus $O(C^{3/4})$,
whereas the other selected point has modulus at most $(1+o(1))C$;
this would contradict $|v_a-v_b|=2C$. Thus both selected points
are neighbours of full minima. By the product in \eqref{neighbours},
the opposite neighbours
divided by $c$ are $-\xi^{-1}+o(1)$ and $\xi^{-1}+o(1)$, respectively.
The difference in \eqref{neighbours} shows that the two second
coordinates at the full minima approach, up to sign,
$(\xi+\xi^{-1})/2$. Units in imaginary quadratic rings have trace in
$\{0,\pm1,\pm2\}$. By finiteness of bounded imaginary quadratic
integers the second coordinates must equal the limits on a subsequence.
The limits $\pm1/2$ are impossible.

If both second coordinates are $\pm1$, the two full minima have
extension zero. Their neighbours give $s\equiv\pm t\pmod c$,
impossible since $|s|+|t|=o(C)$ and $a\ne b$. Otherwise both
coordinates are zero, $\xi=\pm i$ and $a,b$ are Gaussian units by
the congruence $u^2\equiv1\pmod p$. The only pair of distinct
Gaussian units with $ab+1$ a square is $\{1,-1\}$. Indeed $2$
is not a Gaussian square and $1\pm i$ has norm two. Now
$(s+it)(s-it)=2$ bounds $s,t$ and hence $C$. This contradiction
proves $v_a=v_b$. The preservation of \eqref{pell} proves the last
assertion.
\end{proof}

Write $2m,2n$ for the indices and $u_a^2=ah+1$, $u_b^2=bh+1$.
Neither index is zero, since $D/C\to\infty$.
For any signed half-index $m$, the even recurrence gives
\[
 V_{2m}^{(p)}\equiv z_0+2c(m^2p z_0+m s_pu_p)\pmod{2c^2}.
\]
Indeed the polynomial on the right agrees at $m=0,1$ and satisfies
the recurrence modulo $2c^2$. Equating the common root gives
\begin{equation}\label{commcong}
 c\mid(m^2a-n^2b)z_0+msu_a-ntu_b .
\end{equation}
The case $h=0$ is excluded directly by Type~I. Indeed,
$z_0^2=u_a^2=u_b^2=1$, so after changing signs the two origins are
$(1,1)$. Their first coordinates are full minima: if a first
coordinate vanished, its extension would be $-1/c$, which is not
in $\mathcal O_K$ because $|c|=C>1$; every nonzero algebraic
integer has modulus at least one. If $B\le C^{5/6}$, the first
alternative of Proposition~\ref{typeI} gives
$J_{\mathrm{orb}}\gg C^{1/12}$. If $B>C^{5/6}$, the non-Euler hypothesis gives
$1\le |e|\ll C/(AB)$ for the smaller regular extension of
$\{a,b,c\}$. Hence $A\ll C/B<C^{1/6}$, and the second alternative
of Proposition~\ref{typeI} gives the same lower bound. In either
case this contradicts Lemma~\ref{baker}.

\subsection{An irregular common predecessor}
The gap principle applies to any irregular predecessor, with its own
ordering of the entries. The resulting separation will be needed to
compare two nearby regular extensions by a difference quotient.

\begin{lemma}[Regularity of a distinct predecessor]\label{irregprev}
In the range \eqref{separation} the common predecessor $h$, if nonzero and distinct from
$a,b,c$, gives a regular quadruple for all sufficiently large $C$.
\end{lemma}
\begin{proof}
Suppose otherwise. Put $H=|h|$, $X=\max(B,H)$ and $U=\min(A,H)$.
By Lemma~\ref{common}, $H\le(1+o(1))C$. If $H\ge C$ along a
subsequence, then the two largest entries of the irregular
predecessor quadruple are $H,C$ and their ratio tends to one,
contrary to Lemma~\ref{gap}. Hence $H<C$ eventually. Its second
largest modulus is therefore $X$ and its largest modulus is $C$.
Lemma~\ref{baker} implies $X\to\infty$; more precisely,
$X/R_{\mathrm{q}}^v\to\infty$ for every fixed $v>0$. Thus
\begin{equation}\label{prevheight}
 C\gg U^2 X^3,\qquad
 X/R_{\mathrm{q}}^v\to\infty\quad\text{for every fixed }v>0.
\end{equation}
For the second assertion use $\log C\ll(\log(3X))^3\log\log(9X)$.
In addition, $U\ge1$ and $B,H\le X$, so \eqref{prevheight} gives
\begin{equation}\label{prevseparation}
 B,H\le X\ll C^{1/3},\qquad H/C\ll C^{-2/3}=o(1).
\end{equation}

For $p=a,b$, let $f_p$ denote the smaller regular extension of $\{p,h,c\}$. Choose signs
of the initial second coordinates, reversing the signed indices when necessary, so that
\[
 f_p=p+c+h+2pch-2s_pu_p z_0.
\]
Multiplying \eqref{commcong} by $2z_0$ and using $z_0^2\equiv1\pmod c$ yields
\begin{equation}\label{auxcong}
 c\mid (2m^2+m)a-(2n^2+n)b+(m-n)h-mf_a+nf_b.
\end{equation}

Here $m,n\ne0$. If $m=0$, the actual first coordinate is $z_0$
up to sign, so $z^2=ch+1=cd+1$ and hence $d=h$. This contradicts
$D/C\to\infty$ and $|h|\le(1+o(1))C$. The same argument applies
to $n$.

\proofstep{Case 1. $AH\ge R_{\mathrm{q}}^4$}The sum and product of regular extensions, with $p,h=o(C)$ by \eqref{prevheight}, give
\[
 f_p=\frac{c}{4ph}\left(1+O((|p|H)^{-1}+X/C)\right).
\]
Let $S$ denote the expression on the right of \eqref{auxcong}.
The estimates for the smaller extensions give
\[
 |S|\ll R_{\mathrm{q}}^2X+\frac{R_{\mathrm{q}}C}{AH}.
\]
Since $C\gg U^2X^3$, $U\ge1$, and $X/R_{\mathrm{q}}^v\to\infty$ for every
fixed $v>0$, we have
\[
 \frac{|S|}{C}\ll\frac{R_{\mathrm{q}}^2}{U^2X^2}+\frac{R_{\mathrm{q}}}{AH}=o(1).
\]
As $S\in c\mathcal O_K$, it follows that $S=0$. Multiplication
by $4ah/c$ and use of the asymptotic formula for $f_a,f_b$ now give
\begin{equation}\label{ratio}
 m-n a/b=O(R_{\mathrm{q}}^{-3}).
\end{equation}
More precisely, the error is
$O(R_{\mathrm{q}}/(AH)+R_{\mathrm{q}}X/C+R_{\mathrm{q}}^2AHX/C)$. Since $AHX\le UX^2$,
$UX\ge X$, and $X/R_{\mathrm{q}}^v\to\infty$ for every fixed $v>0$,
the last term is $o(R_{\mathrm{q}}^{-3})$. Finally,
$|m|\le |n|A/B+O(R_{\mathrm{q}}^{-3})\le |n|+o(1)$; as $m,n$ are integers,
$|m|\le|n|$ for all sufficiently large terms.

\proofstep{Comparison of the signed indices}We record the signed Binet estimates, uniform for $1\le |v|\le R_{\mathrm{q}}$,
\begin{equation}\label{signedbinet}
 V_{2v}^{(p)}=\begin{cases}
 z_0(4pc)^v(1+o(1)),&v>0,\\
 -\dfrac{z_0}{4ph}(4pc)^{|v|}(1+o(1)),&v<0.
 \end{cases}
\end{equation}
To see this, choose $\sqrt{pc}$ close to $s_p$, so $\lambda_p^2=4pc(1+O((|p|C)^{-1}))$.
Here $V_{2v}^{(p)}$ denotes the coordinate at $2v$ from
$(z_0,u_p)$. The choice of $f_p$ ensures $s_pu_p z_0= pch(1+o(1))$. Since $z_0^2=ch+1$, the initial
Binet coefficients are $2z_0(1+o(1))$ and $-z_0/(2ph)(1+o(1))$, the latter also
following from their product $1-c/p$. The opposite Binet term is negligible even at the
first negative step since its ratio to the main term is $O(|p|H/(|p|C)^2)$. Raising
$\lambda_p^2$ to powers at most $R_{\mathrm{q}}$ incurs only a relative $o(1)$ error.

The equality of the moduli of the two coordinates in
\eqref{signedbinet} forces $m=n$. Put $M=|m|\le N=|n|$ and
$\eta=A/B\le1$. For the four choices of signs the ratio of the
moduli is, up to a uniform factor $1+o(1)$,
\[
 \frac{|V_{2m}^{(a)}|}{|V_{2n}^{(b)}|}
 = (1+o(1))(4BC)^{M-N}
 \begin{cases}
 \eta^M,&m>0,\ n>0,\\
 \eta^{M-1},&m<0,\ n<0,\\
 \eta^M/(4AH),&m<0<n,\\
 4BH\eta^M,&m>0>n.
 \end{cases}
\]
If the indices have the same sign and $M<N$, the ratio tends to
zero. For $m<0<n$ it is $O((AH)^{-1})=o(1)$. For $m>0>n$ and
$M<N$, it is $O(H/C)=o(1)$ by \eqref{prevseparation}.
If $m=-n>0$, \eqref{ratio} yields $|1-\eta|=O(R_{\mathrm{q}}^{-3}/M)$.
Hence $\eta^M=1+O(R_{\mathrm{q}}^{-3})$, and the ratio is asymptotic to
$4BH\to\infty$. The ratio must equal one, so only $m=n$ remains.

\proofstep{Comparison of the smaller regular extensions}With $m=n$, the equality in \eqref{auxcong} yields
\begin{equation}\label{fdiff1}
 \frac{f_a-f_b}{a-b}=2m+1.
\end{equation}

For a uniform difference estimate, use the branches near one and put
\[
 S_0=\sqrt{1+1/(ch)},\qquad \phi_{c,h}(u)=\sqrt{(1+u/c)(1+u/h)},\qquad \psi_{c,h}(u)=\frac{\phi_{c,h}(u)-1}{u}.
\]
The regular extension of smaller modulus is exactly
\[
 f_p=p[1-2ch(S_0-1)]+c+h-2chS_0\psi_{c,h}(1/p).
\]
On $|u|\le1/A$, $\psi_{c,h}'(u)=\int_0^1 x\phi_{c,h}''(xu)\,\dd x=-(1+o(1))/(8h^2)$, because $AH\to\infty$
and $H/C\to0$. In particular, the estimate holds along the whole segment from
$1/b$ to $1/a$. Using
\[
 \frac{\psi_{c,h}(1/a)-\psi_{c,h}(1/b)}{a-b}
  =-\frac1{ab}\int_0^1 \psi_{c,h}'\bigl((1-v)/b+v/a\bigr)\,\dd v
\]
gives
\begin{equation}\label{fdiff2}
 \frac{f_a-f_b}{a-b}= -\frac{c}{4abh}(1+o(1)).
\end{equation}
The term $1-2ch(S_0-1)=O((CH)^{-1})$ is negligible. By \eqref{prevheight}, $C/(ABH)\gg
UX$, so \eqref{fdiff2} contradicts \eqref{fdiff1} and $|m|\le R_{\mathrm{q}}$.

\proofstep{Case 2. $AH<R_{\mathrm{q}}^4$}Now $A,H$ are small, while $X=B$ exceeds every fixed power of $R_{\mathrm{q}}$. Let
$y=f_a/c$. Since $f_a$ is the root of smaller modulus and the product
of the two roots divided by $c^2$ tends to one, $|y|=O(1)$.
The sum and product identities give
\[
 y^2-(4ah+2)y+1=O(R_{\mathrm{q}}^8/C).
\]
Also $f_b/c=O((BH)^{-1})$. From \eqref{auxcong}, some $\xi\in\OK$ satisfies
\[
 \xi+my=O(R_{\mathrm{q}}^2B/C+R_{\mathrm{q}}/(BH)).
\]
Substitution gives $\xi^2+(4ah+2)m\xi+m^2=o(1)$, since $C\gg B^3$ and $B$ exceeds every
fixed power of $R_{\mathrm{q}}$. This algebraic integer must be zero. Completing the square gives
\[
 (\xi+(2ah+1)m)^2=4m^2ah(ah+1).
\]

If $ah+1\ne0$, division by $2m$ and by a root of $ah+1$ shows
that $\sqrt{ah}\in K$. This root is integral, contrary to \eqref{unit}. If $ah=-1$, then $|a|=|h|=1$ and
$f_a=a+h-c$. Remove the multiple $mc$ in \eqref{auxcong}. The remaining expression is
$o(C)$ and must vanish, giving $|nf_b|\ll R_{\mathrm{q}}^2B$. But $|f_b|\asymp C/B\gg B^2$,
contradicting $n\ne0$. This proves the lemma.
\end{proof}

\subsection{Type II and the second predecessor}\label{typeII}

Assume $h$ is distinct from $0,a,b,c$. By Lemma~\ref{irregprev},
we may write $h=e$ as in \eqref{regext}, initially without requiring
$e$ to be the smaller root. Choose the signs so that
\[
 z_0=cr-st,\qquad u_a=at-rs=-q,\qquad u_b=bs-rt=u_* .
\]
Changing $r,s$ together reverses $z_0$ and preserves $e$.
Changing the sign of $s_p$ replaces $M_p$ by $-M_p^{-1}$ and
therefore only reverses an even index.
The signs of $u_a,u_b$ can then be chosen independently by reversing
the corresponding indices. These even representations at $e$ are
the shifted odd representations of Type~II. Indeed,
\[
 M_a(z_0,u_a)^{\mathsf T}=(-t,-r)^{\mathsf T},\qquad
 M_b(z_0,u_b)^{\mathsf T}=(-s,-r)^{\mathsf T}.
\]
This choice avoids any assumption that the two indices point in
the same direction.

\begin{lemma}[Linear relation for a regular predecessor]\label{linprev}
In the range \eqref{separation} a distinct nonzero regular common
predecessor must satisfy
\begin{equation}\label{linearprev}
 ke=U_1a+V_1b+\kappa c,\quad
 k=m-n,\quad U_1=k+2m(m-1),\quad V_1=k-2n(n-1),
\end{equation}
where $\kappa\in\OK$, $k\ne0$ and $m,n\notin\{0,1\}$.
If $AB\le R_{\mathrm{q}}^4$ no such sequence exists. If $AB>R_{\mathrm{q}}^4$, then
$\kappa=0$ and $U_1V_1\ne0$.
\end{lemma}
\begin{proof}
The identities $su_a=-az_0-r$ and $tu_b=-bz_0-r$ transform
\eqref{commcong} into
\[
 c\mid \bigl(m(m-1)a-n(n-1)b\bigr)z_0-kr.
\]
Multiply by $2z_0$ and use $2rz_0=c+e-a-b$ and
$z_0^2\equiv1\pmod c$ to obtain \eqref{linearprev}.
Index zero gives $d=e$, and index one gives the root
$z_0-2cr=-cr-st$ of the other regular extension.
If $m=n$, \eqref{linearprev} implies $c\mid2m(m-1)(a-b)$.
Since $m\notin\{0,1\}$ and $a\ne b$, the divisible element is
nonzero. Its modulus is $O(R_{\mathrm{q}}^2B)=o(C)$, whereas every nonzero
multiple of $c$ in $\OK$ has modulus at least $|c|=C$. This is
impossible. Thus $k=m-n\ne0$.

\proofstep{Case 1. $AB\le R_{\mathrm{q}}^4$}All of $a,b,\kappa$ are small (use $|e|\le2C$ in \eqref{linearprev}).
Set $u=U_1a+V_1b$, $v=u-k(a+b)$. Substituting \eqref{linearprev} into regularity gives
\begin{align*}
 0={}&[(k+\kappa)^2-4k\kappa(ab+1)]c^2\\
 &+[2(k+\kappa)v-4ku(ab+1)]c+v^2-4k^2(ab+1).
\end{align*}
If $ab+1=r^2\ne0$, the leading coefficient cannot vanish.
For $\kappa=0$ it is $k^2\ne0$. Suppose $\kappa\ne0$ and
\[
 (k+\kappa)^2-4k\kappa r^2=0.
\]
The denominator $k+\kappa$ is nonzero, since otherwise the left
side would be $4k^2r^2\ne0$. Hence
\[
 \frac{ab}{r^2}=\left(\frac{k-\kappa}{k+\kappa}\right)^2.
\]
Put $u=r(k-\kappa)/(k+\kappa)\in K$. Then $u^2=ab\ne0$.
Since $u$ is integral over $\OK$, it belongs to $\OK$. But
$r^2-u^2=1$, so \eqref{unit} forces $r=0$, contrary to
$r^2\ne0$.
The resulting quadratic makes $C$ small, a contradiction.

If $ab=-1$, then $a,b$ are units and $e=a+b-c$. Equation
\eqref{linearprev} gives
\[
 c\mid 2m(m-1)a-2n(n-1)b.
\]
Since $m,n\notin\{0,1\}$, both $m(m-1)$ and $n(n-1)$ are positive
integers. The divisible expression has modulus $O(R_{\mathrm{q}}^2B)=o(C)$,
so it must vanish. Consequently
\[
 \frac ba=\frac{m(m-1)}{n(n-1)}\in\Q_{>0}.
\]
But $b/a$ is a unit of $\OK$, and
$\Q\cap\OK^\times=\{\pm1\}$. Thus $b/a=1$, contrary to
$a\ne b$.

\proofstep{Case 2. $AB>R_{\mathrm{q}}^4$}Since $|e|\le(1+o(1))C$, the large root
$4abc(1+o(1))$ cannot be the common predecessor. Thus
\eqref{smalle} gives $\mathcal E=|e|\asymp C/(AB)$. In particular
\begin{equation}\label{zeroquotient}
 |\kappa|\le \frac{|k|\mathcal E+|U_1|A+|V_1|B}{C}
 \ll \frac{R_{\mathrm{q}}}{AB}+\frac{R_{\mathrm{q}}^2B}{C}=o(1).
\end{equation}
Hence $\kappa=0$. If $V_1=0$ then $m=2n^2-n$ and $e=4n^2a$.
Now $q^2-(2na)^2=1$ contradicts \eqref{unit}, since $|2na|\ge2$.
If $U_1=0$, then $n=2m^2-m$ and $e=4m^2b$.
Consequently
\[
 u_*^2=be+1=4m^2b^2+1,
 \qquad u_*^2-(2mb)^2=1.
\]
This contradicts \eqref{unit}, since $|2mb|\ge2$.
\end{proof}

Thus the notation $e=h$ initially allows either regular extension,
but in every surviving case $AB>R_{\mathrm{q}}^4$ the estimate above identifies
it as the smaller one.

To relate \eqref{linearprev} to the predecessor congruences, put
$M=U_1$, $N=-V_1$, $P_0=aM-ek$. Then
\[
 \mathcal H=bN-P_0=\kappa c .
\]
These are the Type~II coefficients of \cite[Section~7.2]{HT}
after shifting the odd indices to $2m-1,2n-1$. Regularity in the
form $(b+c-a-e)^2=4(ae+1)(bc+1)$ gives
\begin{align*}
 (P_0-(a+e)N)^2&\equiv4(ae+1)N^2\pmod c,\\
 (-P_0-\kappa(a+e))^2&\equiv4(ae+1)\kappa^2\pmod b.
\end{align*}
In the zero-quotient case let $g$ be the other regular extension of
$\{a,b,e\}$ besides $c$. Reducing
$(a+g-b-e)^2=4(ag+1)(be+1)$ modulo $e$ and using $bN\equiv aM$
gives the second-predecessor congruence
\[
 \bigl((a+g)N-aM\bigr)^2\equiv4(ag+1)N^2\pmod e .
\]
The right side is $(2wN)^2$ with $w^2=ag+1$.
To avoid a choice of square root modulo a composite ideal, we
retain the exact regularity equation in the next lemma.
The estimate \eqref{zeroquotient} depends only on
\eqref{separation} and $AB>R_{\mathrm{q}}^4$. It applies equally to $C\le B^2$
and $C>B^2$, even when $\mathcal E>B$.

\begin{lemma}[Exclusion of a regular predecessor]\label{ordinary}
There is no unbounded sequence in \eqref{separation} with a
distinct nonzero regular common predecessor.
\end{lemma}
\begin{proof}
By Lemma~\ref{linprev} we may take $AB>R_{\mathrm{q}}^4$ and write
\begin{equation}\label{linmunu}
 e=\mu a+\nu b,\qquad \mu=U_1/k,\qquad \nu=V_1/k.
\end{equation}
Both coefficients are nonzero rationals with small numerators and
denominators. The second predecessor $g$ satisfies
\begin{equation}\label{secondprev}
 c+g=4abe+2(a+b+e),\qquad cg=(a+b-e)^2-4(ab+1).
\end{equation}
It follows that $\min(A,\mathcal E)|g|$ is small. In fact, if $A\le \mathcal E$,
then $A|g|\ll(A+B+\mathcal E)^2/(B\mathcal E)+1$ since $C\asymp AB\mathcal E$.
Here $\mathcal E/B\le|\mu|+|\nu|$ and $B/\mathcal E\le(1+|\mu|)/|\nu|$.
If $\mathcal E<A$, use $\mathcal E|g|\ll(A+B+\mathcal E)^2/(AB)+1$ and
$B/A\le(1+|\mu|)/|\nu|$.

\proofstep{Case 1. $g\ne0$ and $A\le \mathcal E$}Both $a$ and $g$ are
small. Eliminate $c$ from \eqref{secondprev} to obtain
\begin{equation}\label{polya}
 g\{4abe+2(a+b+e)-g\}-(a+b-e)^2+4(ab+1)=0.
\end{equation}
After substituting \eqref{linmunu} this is a polynomial in $b$
with quadratic coefficient $4ag\nu-(1-\nu)^2$. If this coefficient
vanishes, then $ag\in\Q\cap\OK=\Z$ and $\nu$ is a rational root of
$X^2-(4ag+2)X+1$. Thus $\nu=\pm1$ and, since $ag\ne0$,
necessarily $\nu=-1$ and $ag=-1$. From $V_1=-k$ we get
$m=n^2$ and $\mu=1+2n(n+1)$. The constant coefficient in
\eqref{polya} becomes
\[
 -\bigl((\mu-1)a+a^{-1}\bigr)^2 .
\]
If it vanished, then
\[
 a^2=-\frac{1}{2n(n+1)}.
\]
Since $m=n^2$ and $m,n\notin\{0,1\}$, we have
$n\notin\{-1,0,1\}$ and hence $|2n(n+1)|\ge4$.
The right-hand side is therefore a nonintegral rational number,
whereas $a^2\in\OK\cap\Q=\Z$. This is impossible.
Thus the polynomial is nonzero and $b$ is small.

\proofstep{Case 2. $g\ne0$ and $\mathcal E<A$}Both $e$ and $g$ are small. Substitute
$b=(ke-U_1a)/V_1$ into $\Reg(a,b,e,g)=0$ and clear $V_1^2$.
The quadratic coefficient in $a$ is
\[
 (U_1+V_1)^2+4U_1V_1eg .
\]
If it vanishes, then
\[
 eg=-\frac{(U_1+V_1)^2}{4U_1V_1}\in\Q.
\]
Since $eg$ is an algebraic integer, $eg\in\Z$. With
$x=U_1/V_1\in\Q^\times$, the vanishing equation becomes
\[
 x^2+(4eg+2)x+1=0.
\]
The rational root theorem gives $x=\pm1$. If $x=-1$, then
$eg=0$, contrary to $e,g\ne0$. If $x=1$, then $eg=-1$ and
$U_1=V_1$, whereas
\[
 U_1-V_1=2m(m-1)+2n(n-1)>0,
\]
because $m,n\in\Z\setminus\{0,1\}$. This is again impossible.
Thus the coefficient is nonzero, with no exceptional imaginary
quadratic case. This gives the required nonvanishing without any
assertion about the individual signs of $M,N$. Thus $a$, and then
$b$, are small. In both cases with $g\ne0$,
\eqref{linmunu} and \eqref{secondprev} now make $e$ and $c$ small,
a contradiction.

\proofstep{Case 3. $g=0$}Equation \eqref{secondprev} gives, after substituting \eqref{linmunu}, the factorization
\[
 (m^2a-n^2b)((m-1)^2a-(n-1)^2b)=k^2.
\]
Both factors are nonzero algebraic integers of modulus at most $k^2$. Their coefficient
matrix has determinant $k(2mn-m-n)$, nonzero since $(2m-1)(2n-1)=1$ would force
$m=n\in\{0,1\}$. Thus $a,b$, and then $e,c$, are small, again impossible.
\end{proof}

\subsection{A repeated predecessor}

\begin{lemma}[Exclusion of a repeated predecessor]\label{repeat}
The common predecessor cannot equal an entry of the triple in an
unbounded sequence satisfying \eqref{separation}.
\end{lemma}
\begin{proof}
For a repeated predecessor, \eqref{unit} forces the repeated element to be $\pm i$. It
cannot be $c$, and if necessary interchange $a,b$ (their moduli are both one in the only
additional case $h=b$). Thus $h=a=\pm i$, $z_0=s$, $u_a=0$, $u_b=r$. Let $e$ be the
smaller regular extension of $\{a,b,c\}$, choosing the sign of $r$ consistently by
reversing $n$. With the chosen signs,
$e=a+b+c+2abc-2rst$, so
$2rst=a+b+c+2abc-e$. Multiplying \eqref{commcong} by $2s$ and
using $s^2=ac+1$ gives, modulo $c$,
\[
 0\equiv 2(m^2a-n^2b)-n(a+b+c+2abc-e)
 \equiv (2m^2-n)a-(2n^2+n)b+ne.
\]
Thus for some $\kappa\in\OK$,
\[
 ne=(n-2m^2)a+(2n^2+n)b+\kappa c.
\]
Here $n\ne0$ and $ab+1\ne0$ (otherwise $b=a$). If $B\le R_{\mathrm{q}}^4$,
then $B=o(C)$. Since $a$ is a unit,
$1+2ab\ne0$ in $\mathcal O_K$, and therefore
\[
 |e+e'|=2|c(1+2ab)+a+b|\gg C,
 \qquad |ee'|\ll C^2.
\]
As $e$ is the smaller regular extension, this gives $|e|\ll C$.
It follows from the displayed relation for $ne$ that
$|\kappa|\ll R_{\mathrm{q}}+R_{\mathrm{q}}^2B/C=O(R_{\mathrm{q}})$, so $\kappa$ is small. Write
\[
 e=\alpha a+\beta b+\delta c,
 \qquad \alpha=1-\frac{2m^2}{n},\quad
 \beta=2n+1,\quad \delta=\frac{\kappa}{n}.
\]
Substituting this into the regularity equation
\[
 (a+b-c-e)^2=4(ab+1)(ce+1)
\]
and multiplying by $n^2$, we obtain a quadratic equation in $c$
whose leading coefficient is
\[
 (n+\kappa)^2-4n\kappa(ab+1).
\]
This coefficient is nonzero. Indeed, if it vanished, then
$n+\kappa\ne0$ and
\[
 w=\frac{r(n-\kappa)}{n+\kappa}\in K,
 \qquad r^2=ab+1,
\]
would satisfy $w^2=ab$. Since $w$ is integral over $\mathcal O_K$,
we have $w\in\mathcal O_K$, and then $r^2-w^2=1$ contradicts
\eqref{unit} (with $r\ne0$). All coefficients of this quadratic
are small. The Cauchy root bound therefore makes $c$ small,
contrary to $C\to\infty$.

\proofstep{Case $B>R_{\mathrm{q}}^4$}Equation \eqref{smalle} gives $\mathcal E=|e|\asymp C/B$.
The displayed relation for $ne$ therefore yields
\[
 |\kappa|\le
 \frac{|n|\mathcal E+|n-2m^2|A+|2n^2+n|B}{C}
 \ll \frac{R_{\mathrm{q}}}{B}+\frac{R_{\mathrm{q}}^2B}{C}
 =o(1),
\]
using $A=1$, $B>R_{\mathrm{q}}^4$ and $C\ge BR_{\mathrm{q}}^3$. Since
$\kappa\in\OK$, we have $\kappa=0$. Thus
$e=\mu a+\nu b$ with $\mu=1-2m^2/n$ and $\nu=2n+1$.
Since $|m|,|n|\le R_{\mathrm{q}}$ and $n\ne0$, we have
$|\mu|\ll R_{\mathrm{q}}^2$ and $|\nu|\ll R_{\mathrm{q}}$; moreover $\nu=2n+1$
is a nonzero odd integer, so $|\nu|\ge1$. As $A=1$ and $B>R_{\mathrm{q}}^4$,
\[
 B-O(R_{\mathrm{q}}^2)\le |e|\le O(R_{\mathrm{q}}B).
\]
In particular, $B/\mathcal E\ll1$ and $\mathcal E/B\ll R_{\mathrm{q}}$. In addition,
\eqref{smalle} gives $|e|\asymp C/B$, so $|e|/C\to0$.
Thus $e$ is distinct from $0,a,c$ for large $C$. We also exclude
$e=b$ explicitly. In that case regularity of the repeated quadruple
$\{a,b,c,b\}$ gives
$(a-c)^2=4(ab+1)(bc+1)=4r^2t^2$. Choose
$\varepsilon\in\{\pm1\}$ with $a-c=2\varepsilon rt$ and put
$x=\varepsilon t/r$. Since $r\ne0$ and
$x^2+2bx-1=0$, the element $x$ is integral over $\mathcal O_K$;
thus $x\in\mathcal O_K$. Therefore
$(x+b)^2-b^2=1$. Applying \eqref{unit} with $u=b$ gives
$b=\pm i$, contrary to $B>R_{\mathrm{q}}^4$. The second identity in \eqref{secondprev}, together with
$C\asymp B|e|$, gives directly
\[
 |g|\ll \frac{(1+B+|e|)^2}{B|e|}+1\ll R_{\mathrm{q}}^2,
\]
using $B/\mathcal E\ll1$ and $\mathcal E/B\ll R_{\mathrm{q}}$. Thus $g$ is small,
including when $\mu=0$.

If $g\ne0$, use \eqref{polya}. Its quadratic coefficient as a
polynomial in $b$ is $4ag\nu-(1-\nu)^2$. If it vanished, then
$ag\in\mathbb Z$ and the rational root theorem would give
$\nu=\pm1$. Since $\nu=2n+1$ and $n\ne0$, only $\nu=-1$
remains. In that case $n=-1$, $ag=-1$, and $\mu=1+2m^2$.
The constant coefficient is then
\[
 -\bigl((\mu-1)a+a^{-1}\bigr)^2,
\]
which is nonzero because $a=\pm i$ and $2m^2\ne1$.
Thus the polynomial is nonzero. If $g=0$, use
$(a+b-e)^2=4(ab+1)$ directly, whose leading coefficient as a
polynomial in $b$ is $(1-\nu)^2=4n^2\ne0$. In either case the
resulting nonzero polynomial has small coefficients, so $b$ is
small and then $c$ is small. This completes the proof in the range
\eqref{separation}.
\end{proof}

\section{Balanced non-Euler triples}\label{balanced}

It remains to consider $B>C/R_{\mathrm{q}}^3$ with $e\ne0$, where $e$ denotes
the smaller regular extension of the triple. From \eqref{sumprod}
we have $A|e|\ll R_{\mathrm{q}}^3$, hence $A,|e|\ll R_{\mathrm{q}}^3$ and
$|q|\ll R_{\mathrm{q}}^{3/2}$. The relation between $b,c$ in \eqref{qconic}
will separate the coefficients of a congruence modulo $c$.

\begin{lemma}[Quadratic congruence rigidity]\label{rigid}
Suppose $X^2-2qX+1$ is irreducible over $K$. If $L,R_0,R_1\in\OK$ are small, and $c\mid Lt+R_0+R_1s$, then
\[
 L=R_0=R_1=0
\]
for large $C$ along the sequence.
\end{lemma}
\begin{proof}
Put $\mathcal W=R_0+R_1s$, so $\mathcal W=O(R_{\mathrm{q}}^v\sqrt C)$ for a fixed $v$, and write $Lt+\mathcal W=\xi c$. Since
$|t|\le C+1$, $\xi$ is small. Substitution in \eqref{qconic} gives exactly
\[
 (\xi^2-2qL\xi+L^2)c^2+[2(qL-\xi)\mathcal W-L^2(a+e)]c+\mathcal W^2-L^2=0.
\]
It follows that $|\xi^2-2qL\xi+L^2|=o(1)$. This algebraic integer is zero. Irreducibility
gives $L=\xi=0$. Now $R_0+R_1s=0$, so $R_1=0$ since $|s|\gg\sqrt C$ and a nonzero $R_1$
has modulus at least one. Also $R_0=0$.
\end{proof}

The quadratic is reducible only if $q=0$ and $K=\Q(i)$. In fact, a root $\zeta\in K$ and
its inverse are algebraic integers, hence units. Thus $q=(\zeta+\zeta^{-1})/2$ is a real
algebraic integer of modulus at most one. Since $ae\ne0$, $q^2\ne1$. Thus $q=0$ and
$\zeta^2=-1$.

\subsection{The possible origins}

At a minimum of the $b,c$ orbit, \eqref{minbd} gives
$|h|\ll R_{\mathrm{q}}^{3/2}$. The cases $h=b$ and $h=c$ are
impossible: they would respectively give $u^2=b^2+1$ or
$w^2=c^2+1$, and \eqref{unit} would force $b=\pm i$ or
$c=\pm i$, contrary to $B,C\to\infty$. If $h\ne0,a$,
compare $\Phi_{b,c}(h)$ and $\Phi_{b,c}(a)$. Both terms in
\eqref{Fdiff} tend to zero since $B>C/R_{\mathrm{q}}^3$ and
$a,h$ are small. Hence $h$ is one of the regular extensions
$e,e'$. Since $AB>C/R_{\mathrm{q}}^3\to\infty$, the sum and
product formulas give $|e+e'|\asymp ABC$ and
$|ee'|\ll C^2$. Thus the smaller extension satisfies
$|e|\ll C/(AB)$ and the larger one satisfies
$|e'|\asymp ABC$. The bounded minimum therefore equals $e$.
The three origins
$0,a,e$ give, up to signs, the initial vectors
$(1,1),(s,r),(z_*,u_*)$. The last two belong to one orbit because
\[
 M_b^{-1}(s,r)^{\mathsf T}=(-z_*,-u_*)^{\mathsf T}.
\]
Thus we only need the first two vectors, with arbitrary signed $k$.
For $(1,1)$ we have $k\ne0$. For $(s,r)$ we may exclude $k=0,-1,1$,
since these give $a,e,e'$, respectively.

\proofstep{The $(a,c)$ origin}Suppose first that $X^2-2qX+1$ is irreducible over $K$.
Modulo $c$ the first coordinate at even steps retains its initial
value, and at odd steps it is multiplied by $s_p$. Since
$s^2\equiv t^2\equiv1$ and $st\equiv-z_*$, the first coordinate
at an $a,c$ minimum is congruent, up to sign, to $1,s,z_*$ or $t$.
The first three have modulus $o(C)$, so any such congruence gives
an equality up to sign by \eqref{minbd}. The last alternative would
give $t=\xi c+O(C^{3/4})$ for bounded $\xi\in\OK$. Substituting in
\eqref{qconic} gives $\xi^2-2q\xi+1=o(1)$ and hence a root in $K$.
Consequently the only possible $a,c$ origins are $0,a,e$.
The origin $a$ requires $a=\pm i$ and $u_a=0$, by \eqref{unit}.

\Needspace{10\baselineskip}
\subsection{Comparing the extensions}

\proofstep{Comparison of the five origins}For clarity write $\Theta=qt$. The following table lists the value of
$d$ modulo $c$ for each of the five initial vectors. Each row
holds for both parities of the index.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ccll@{}}
\toprule
Pair & Origin & Initial vector & Extension modulo $c$\\
\midrule
$a,c$ & $0$ & $(1,1)$   & $j^2a+2js$\\
      & $a$ & $(s,0)$   & $(j^2+1)a$\\
      & $e$ & $(z_*,-q)$& $e+j^2a+2j\Theta$\\
\midrule
$b,c$ & $0$ & $(1,1)$   & $k^2(a+e)+2k(qk+1)t$\\
      & $a$ & $(s,r)$   & $(k+1)^2a+k^2e+2k(k+1)\Theta$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, use \eqref{squareone} with
\[
 sz_*\equiv-t,\qquad b\equiv a+e+2qt,\qquad
 2rst\equiv a+b-e\pmod c .
\]
In each comparison Lemma~\ref{rigid} makes the coefficients of $s$
and $t$ and the remaining constant term vanish separately.

If the left origin is zero, the coefficient $2j$ of $s$ gives $j=0$,
which is impossible. If it is $a$, then $a=\pm i$ and $q\ne0$
in the irreducible case. A right origin zero would give $qk=-1$,
so $q=\pm1$ since $k$ is a nonzero integer. This contradicts
$ae\ne0$. A right origin $a$ would give $k(k+1)=0$, already excluded.

\proofstep{Parity and the non-Gaussian cases}The left origin is therefore $e$. If the right origin is zero,
the equality of the first coordinates up to sign forces $j,k$
both odd. Indeed, the left residues are $z_*$ for even $j$ and
$-t$ for odd $j$, while the right residues are $1$ and $t$.
Here $z_*\not\equiv\pm1$ because $|z_*|=o(C)$ and $e\ne0$.
Also $t$ cannot equal either of these small residues up to sign
modulo $c$, by the same quadratic argument as above. The coefficient
of $t$ now gives
\[
 q(j-k^2)=k .
\]
The left side belongs to $2\OK$ while an odd rational integer
does not. This excludes the match, including $q=0$.

For a right origin $a$ we obtain
\begin{equation}\label{lastmatch}
 q\bigl(j-k(k+1)\bigr)=0,\qquad
 \bigl(j^2-(k+1)^2\bigr)a=(k^2-1)e.
\end{equation}

If $q\ne0$, substitution gives $e=(k+1)^2a$.
Now $q^2-((k+1)a)^2=1$ contradicts \eqref{unit} and $q\ne0$.

Suppose $q=0$ and $K\ne\Q(i)$. We have $ae=-1$, so $a,e$ are
units. Since $k^2\ne1$, the second equation of \eqref{lastmatch}
makes $e/a$ rational. It must equal $-1$, as $e=a$ would force
$a=\pm i$. Thus $e=-a$, and $b+c=a+e+2qt=0$, so $B=C$.
The second equation then gives $j^2=2(k+1)$, whence $k\ge3$
and $|j|\le k$ (the value $k=2$ would give $j^2=6$).
Write the two first
coordinates as
\[
 A_e(j)=z_*T_j(s),\qquad B_a(k)=sT_k(t)+crU_{k-1}(t).
\]
Here $B\sim C$, $|s|,|r|,|z_*|\asymp\sqrt C$, and $|t|\sim C$.
The recurrence gives $|A_e(j)|\ll\sqrt C(3\sqrt C)^{|j|}$.
On the right $B_a(1)=2cr-z_*$ has modulus $\asymp C^{3/2}$.
Each further step grows by a factor at least $2|t|-1>C/2$.
These estimates contradict $|A_e(j)|=|B_a(k)|$ uniformly for
$k\ge3$ and $|j|\le k$.

\subsection{The Gaussian case}\label{gauss}

Let $q=0$ and $K=\Q(i)$. If $a=\pm1$, then $e=-a$ and
$(r+is)(r-is)=2$, which bounds $C$. Otherwise $a=e=\pm i$.
We may take $r=as$, $t=s^2$. Indeed $b+c=2a$ and $q=0$.
Put $h=ac=s^2-1$. Then $t=1+h$ and $z_*=-s$.
The possible residues at the $a,c$ minimum are now $\pm1,\pm s$,
so the only origins are $0,a$. Moreover
$M_b^{-1}(s,r)^{\mathsf T}=(s,-r)^{\mathsf T}$, whence
$B_a(-k-1)=B_a(k)$. We may take $k\ge0$ for this orbit.

Modulo $c$ the two values on the right in the table become
$2k^2a+2k$ and $(2k^2+2k+1)a$. All congruences lift to equalities
since their differences have modulus $O(R_{\mathrm{q}}^2+R_{\mathrm{q}}\sqrt C)=o(C)$.
The left origin zero is impossible, since $|s|\asymp\sqrt C$
forces $j=0$. The left origin $a$ cannot match the right origin
zero, since $a$ is purely imaginary and $k\ne0$ on that orbit.
It remains to have
\[
 j^2=2k(k+1),\qquad k\ge2.
\]
Thus $j=2m$. At the left origin we may use the vector $(s,0)$:
the regular origin $(z_*,-q)=(-s,0)$ differs from it only by an
overall sign, which does not change any extension. With these
choices the two first coordinates are
\[
 sT_{2m}(s)=sT_m(1+2h),\qquad
 B_a(k)=s\{T_k(1+h)+hU_{k-1}(1+h)\},
\]
where the second identity uses $r=as$ and $cr=hs$.
Their squares are equal and both coordinates are congruent to
$s\pmod c$, since $h=ac\equiv0\pmod c$ and $T_i(1)=1$.
The negative sign in the equality of the coordinates would imply
$c\mid2s$. Multiplication by $s$ and $s^2\equiv1\pmod c$ would
then give $c\mid2$, which is impossible for $C>2$.
Thus the coordinates themselves agree. Since $s\ne0$, cancellation
of $s$ gives the exact equality
\begin{equation}\label{gausspoly}
 T_m(1+2h)=T_k(1+h)+hU_{k-1}(1+h).
\end{equation}
Put $x=k(k+1)=2m^2$ and define the integer polynomial
\[
 \mathcal P(\mathsf X)=T_m(1+2\mathsf X)-T_k(1+\mathsf X)-\mathsf XU_{k-1}(1+\mathsf X).
\]
The two sides of \eqref{gausspoly} have coefficients
$1,x,x(x-2)/6$ in degrees $0,1,2$. Using
$T_i'''(1)=i^2(i^2-1)(i^2-4)/15$ and $T_k'=kU_{k-1}$, the
coefficient of $\mathsf X^3$ in $\mathcal P(\mathsf X)$ is
\[
 \frac4{45}m^2(m^2-1)(m^2-4)
 -\frac{x(x-2)(x-6)}{90}
 =-\frac{x(x-2)}{45}.
\]
Since $\mathcal P(\mathsf X)/\mathsf X^3\in\Z[\mathsf X]$ and $\mathcal P(h)=0$ with $h\ne0$,
reduction of $(\mathcal P(\mathsf X)/\mathsf X^3)|_{\mathsf X=h}$ modulo $h$ shows that
$h$ divides the nonzero integer $x(x-2)/45$ in $\OK$.
This gives $C=|h|\ll R_{\mathrm{q}}^4$, the final contradiction.

\section{Effective bounds}\label{sec:effective}

We now make the preceding argument effective. The constants below are
deliberately generous. Put
\[
 C_0=\exp(10^{100}),\qquad L_C=\log(3C),\qquad R_{\mathrm{eff}}=L_C^4.
\]
Except where explicitly stated otherwise, the estimates in this
section are used for $C\ge C_0$. In this range $R_{\mathrm{eff}}>10^{400}$ and
$C>R_{\mathrm{eff}}^{4000}$. We retain the exact identities of the preceding
sections and give numerical estimates for the thresholds used in
the proof of Theorem~\ref{main}.

\subsection{The logarithmic-form estimate}

\begin{lemma}[Explicit Baker bound]\label{effective-baker}
Suppose $C\ge3$ and $D>100C$. At the common vertex $c$, let $J_{\mathrm{bal}}$ be
the maximum of one and the two balanced indices. Then
\[
 \log D\le10^{24}L_C^3\log(J_{\mathrm{bal}}+2),\qquad
 J_{\mathrm{bal}}\le14\frac{\log D}{L_C}.
\]
For $C\ge C_0$, the same estimates hold at any common vertex $v$ of
modulus at least $C/5$, with $s_{p,v}^2=pv+1$. If $C<3$ and $D>100C$, then
$\log D<10^{28}$.
\end{lemma}

\begin{proof}
Write $v$ for the common vertex, and $p$ for either of the other
vertices. Choose the root $\lambda_p$ of larger modulus of the
Pell unit, and balance the Binet coefficients as in
Lemma~\ref{baker}, with $c$ replaced by $v$. Write
$P=|p|$, $V=|v|$, and $\delta_p=|1-v/p|$. Since $1\le P,V\le C$,
\[
 \frac1C\le \delta_p\le 1+\frac CP,\qquad
 |\lambda_p|\le3\sqrt{PC},\qquad
 |p\alpha_{p,0}|,|p\beta_{p,0}|\le\sqrt6\,C^{3/2}.
\]
The last bound follows from the balancing inequality and
$P^2\delta_p|\lambda_p|\le6P^{3/2}C^{3/2}$. The conjugates of
$p\alpha_{p,0}$ are bounded by the same number. Thus
$h(p\alpha_{p,0})\le2L_C$, $h(\alpha_{p,0})\le3L_C$, and
$h(\lambda_p)\le L_C$.

We use the modified height
$h'(\alpha)=\max\{h(\alpha),|\log\alpha|/d,1/d\}$
for principal logarithms in the common field of degree $2\le d\le8$.
The Baker--W\"ustholz constant for at most four logarithms is at most
\[
 18(5)!\,4^5\,256^6\log64<2.6\cdot10^{21}.
\]
The height inequality $|\log|\alpha||/d\le h(\alpha)$ and the bound
$|\arg\alpha|\le\pi$ show that the modified heights for the four
logarithms in Lemma~\ref{baker} can be taken to be
$8L_C,3L_C,3L_C,2$, respectively. Here $h'(-1)\le\pi/2<2$.
Omitting factors equal to one only decreases the stated upper bound
for the product. The logarithm of the coefficient bound is at most
$2\log(J_{\mathrm{bal}}+2)$, since comparison of arguments gives $|2\xi|\le2J_{\mathrm{bal}}+2$.
The nonzero expression $\Gamma$ in that lemma satisfies
\[
 |\Gamma|\le\frac{2(1+V)}{VD-1}\le\frac{16}{D}.
\]
Thus $|\log(1+\Gamma)|\le32/D$. Applying \cite{BW} and absorbing
$\log32$ gives the asserted bound with coefficient $10^{24}$,
since $2.6\cdot10^{21}\cdot144\cdot2<10^{24}$.

At the common vertex $c$ and $C\ge3$, $|\lambda_p|\ge\sqrt C$.
At a vertex $V\ge C/5$ and $C\ge C_0$, the weaker lower bound
$\log|\lambda_p|\ge L_C/4$ suffices. Indeed the reciprocal pair
$s_{p,v}\pm\sqrt{pv}$ has larger modulus at least $\sqrt{PV}$.
In both cases $|\alpha_p|\le3\sqrt{CD}$, so balancing gives
\[
 j_p\le\frac12+\frac{\log(3C\sqrt D)}{L_C/4}
 \le 14\frac{\log D}{L_C},
\]
where $D>100C$ absorbs the constant terms.

For $C<3$, choose a common vertex for which neither incident product
is $-1$. There is at most one such pair in a triple. Then
$1/3\le \delta_p\le4$, $|\lambda_p|<9$, and the balanced coefficients
have modulus at most six. For the lower bound on $|\lambda_p|$, use
$\lambda_p+\lambda_p^{-1}=2s_{p,v}$. If $s_{p,v}$ is not real, then
$|\operatorname{Im}s_{p,v}|\ge\sqrt3/2$, and the larger modulus is at
least $(\sqrt3+\sqrt7)/2>2.1$. If $s_{p,v}$ is real, then it is a
rational integer different from $0,\pm1$, and the larger modulus is
at least $2+\sqrt3$. The modified heights can therefore be taken as
$10,5,5,2$ (use $|p\alpha_{p,0}|\le18$). Baker--W\"ustholz gives
$\log D\le10^{25}\log(J_{\mathrm{bal}}+2)$, and balancing gives
$J_{\mathrm{bal}}+2\le20\log D$ for $D>100C$. If $Y=\log D\ge10^{28}$,
then $10^{25}\log(20Y)<Y$, a contradiction.
\end{proof}

\begin{lemma}[Consequences of the explicit Baker bound]\label{effective-solve}
If $C<C_0$, then $\log D<8\cdot10^{326}$. If $C\ge C_0$ and
$D>100C$, the balanced indices at any common vertex of modulus
at least $C/5$ satisfy $J_{\mathrm{bal}}<R_{\mathrm{eff}}/2$. In particular all indices used in
the sequel, including the bounded shifts to the specified origins,
have modulus at most $R_{\mathrm{eff}}$.
\end{lemma}

\begin{proof}
If $3\le C<C_0$ and $D>100C$, the previous lemma gives, for
$Y=\log D$,
\[
 Y\le10^{24}L_C^3\log(16Y/L_C).
\]
Put $Y_0=8\cdot10^{326}$. Since $1<L_C<10^{100}+2$ and
$\log(16Y_0)<760$, we have
\[
 10^{24}L_C^3\log(16Y_0/L_C)
 <760\cdot10^{24}(10^{100}+2)^3<Y_0.
\]
As $\log(16Y/L_C)/Y$ decreases for $Y\ge Y_0$, we obtain
$Y<Y_0$. If $D\le100C$ the bound is immediate. For $C<3$
and $D>100C$ it follows from Lemma~\ref{effective-baker}.

For $C\ge C_0$ combine the two inequalities of the previous lemma:
\[
 J_{\mathrm{bal}}\le14\cdot10^{24}L_C^2\log(J_{\mathrm{bal}}+2).
\]
The function $\log(J_{\mathrm{bal}}+2)/J_{\mathrm{bal}}$ decreases for $J_{\mathrm{bal}}>0$. At $J_{\mathrm{bal}}=R_{\mathrm{eff}}/2=L_C^4/2$,
the quotient of the right-hand side by $J_{\mathrm{bal}}$ is at most
$112\cdot10^{24}\log L_C/L_C^2<1$. Hence $J_{\mathrm{bal}}<R_{\mathrm{eff}}/2$.
At these vertices $|\lambda_p|>4$. The comparison in
Lemma~\ref{baker} is then numerical: for $|v|\ge2$ the lower
bound for $|z_v|$ exceeds the upper bound at the balanced origin.
Thus a full minimum is at distance at most one from the balanced
origin. Every origin used below is either that minimum or one of
its two neighbours, so the total shift from the balanced origin
is at most two. The Gaussian reflection $k\mapsto-k-1$ adds at
most one further unit. Hence every index used below is bounded by
$R_{\mathrm{eff}}/2+3<R_{\mathrm{eff}}$. This argument applies
also at the common vertex $b$ used for the third Euler orbit,
since $B\ge C/5$ and the same Baker estimate was proved for every
common vertex of modulus at least $C/5$.
\end{proof}

\subsection{A numerical gap principle}

\begin{lemma}[Explicit gap]\label{effective-gap}
If $C\ge10^6$ and the quadruple is irregular, then
\[
 D>100C,\qquad D\ge\frac{A^2C^3}{10}.
\]
\end{lemma}

\begin{proof}
In the notation of Lemma~\ref{gap}, for $V\ge10$ and $|u|\le1$,
\[
 |\phi_{v,w}(u)|\ge0.9,\qquad
 |\phi_{v,w}''(u)|\le\frac{1.4}{V^2},\qquad
 |\psi_{v,w}'(u)|\le\frac{0.7}{V^2}.
\]
Also, since $|vw|\ge100$,
\[
 \left|\sqrt{vw+1}-\sqrt{vw}\right|
 \le\frac{0.51}{\sqrt{VW}}.
\]
Consequently
\begin{equation}\label{explicitFdiff}
 |\Phi_{v,w}(p_1)-\Phi_{v,w}(p_2)|
 \le
 0.7\frac{|p_1-p_2|}{|p_1p_2|}
       \frac{\sqrt W}{V^{3/2}}
 +0.51\frac{|p_1-p_2|}{\sqrt{VW}}.
\end{equation}
For an irregular quadruple the left side is at least one.

Suppose first that $D\le100C$. If $A\le0.9C$, use
$v=c,w=d,p_1=a,p_2=b$. The second term in \eqref{explicitFdiff} is at most
$0.51(1.9)\sqrt{C/D}\le0.969$, while the first is at most
$14/C$. If $A>0.9C$, choose the closest pair among the first
three entries. Their distance is at most $\sqrt3C$, and the
remaining entry has modulus at least $0.9C$. The second term
is at most
\[
 \frac{0.51\sqrt3}{\sqrt{0.9}}<0.932,
\]
and the first is less than $20/C^2$. Both cases contradict
the lower bound one. Hence $D>100C$.

Now use $v=c,w=d,p_1=a,p_2=b$. The second term is less than
$0.102$. Thus the first term is at least $0.898$, and
\[
 0.7\frac{2B}{AB}\frac{\sqrt D}{C^{3/2}}
 \ge0.898.
\]
Squaring gives the asserted weaker bound
$D\ge A^2C^3/10$.
\end{proof}

For later use, if $AB\ge6$ and $C\ge C_0$, the sum and product
identities give
\[
 |e+e'|\ge4ABC-6C\ge3ABC,\qquad |ee'|\le14C^2.
\]
Since $|e'|\ge|e+e'|/2$, the smaller regular extension satisfies
\begin{equation}\label{effective-small-general}
 |e|\le\frac{10C}{AB}.
\end{equation}

\subsection{An explicit Type I bound}

\begin{proposition}[Quantitative Type I]\label{effective-typeI}
Suppose $C\ge C_0$ and
\[
 cd+1=Z_j(s;c)^2=Z_k(t;c)^2
\]
is an irregular extension. If either
$B\le C^{5/6}$ or $A\le10C^{1/6}$, then
\[
 \max\{|j|,|k|\}>\frac{C^{1/12}}{10^6}.
\]
\end{proposition}

\begin{proof}
Put $J_{\mathrm{orb}}=\max(|j|,|k|)$ and assume
$J_{\mathrm{orb}}\le C^{1/12}/10^6$. The congruences in
\eqref{typeIbasic} give
\[
 jX-kY=Lc,\qquad
 3L\equiv P+X^2-Y^2\pmod c,
 \qquad |L|\le 10J_{\mathrm{orb}}^2.
\]

If $B\le C^{5/6}$, then
\[
 |Lc|\le 2J_{\mathrm{orb}}^2B+8J_{\mathrm{orb}}\sqrt{BC}<C.
\]
Thus $L=0$. With $I=j^2a-k^2b$, multiplication of
$I+2(js-kt)=0$ by $js+kt$ gives
\[
 I(2c+js+kt)=2(k^2-j^2).
\]
The factor on the left has modulus at least $C$, whereas
$|2(k^2-j^2)|\le2J_{\mathrm{orb}}^2<C$. Hence $I=0$, which gives $a=b$,
a contradiction.

Suppose instead that $A\le10C^{1/6}$. The second congruence in
\eqref{typeIbasic}, after multiplication by $k^2$, gives
\[
 3k^2L\equiv
 P(k^2-j^2a^2-4jas-4)\pmod c.
\]
The difference of the two sides has modulus less than $C$:
indeed it is bounded by
\[
 50J_{\mathrm{orb}}^4(1+A^2)+50J_{\mathrm{orb}}^3A\sqrt{AC}
 <C.
\]
It is therefore zero. If $P\ne0$, the term $4jas$ dominates
the other terms in the parenthesis, and the right side has
modulus at least $2\sqrt C$, while the left side is at most
$30J_{\mathrm{orb}}^4<\sqrt C$. This is impossible.

Thus $P=0$, so $k=\pm j$, and the same equality gives $L=0$.
The exact factorization in Proposition~\ref{typeI} is
\[
 (jr-ja-2s)(jr+ja+2s)=j^2-4.
\]
Here $|ja+2s|\ge|s|\ge\sqrt{C-1}>J_{\mathrm{orb}}^2+4$, since
$|j|A/|s|\le 2J_{\mathrm{orb}}\sqrt{A/C}<1$. If the product is nonzero,
each factor has modulus at most $J_{\mathrm{orb}}^2+4$, which is impossible.
If the product vanishes, $j=\pm2$, and the exact calculation
in Proposition~\ref{typeI} identifies the extension as regular.
This contradicts irregularity.
\end{proof}

\subsection{Euler triples with explicit indices}

\begin{proposition}[Effective Euler exclusion]\label{effective-euler}
There is no irregular Euler quadruple with $C\ge C_0$.
\end{proposition}

\begin{proof}
By Lemmas~\ref{effective-gap} and~\ref{effective-solve}, the
indices from balanced origins, minima and the required adjacent
origins have modulus at most $R_{\mathrm{eff}}$. We first give the numerical
origin reduction, so that no unspecified threshold in
Lemma~\ref{Eulerorigins} is needed.

Since $c=a+b+2r$, we have $C\le2B+2\sqrt{B^2+1}\le5B$
for $C\ge C_0$. Thus $|t|\ge C/3$.
At a minimum of the $(b,c)$ orbit the neighbour identity gives
$|w|^2\le C|b-c|/(|t|-1)\le8C$, so its extension $h$ has
$|h|\le9$. The cases $h=b$ and $h=c$ are impossible: if $h=b$,
the second coordinate satisfies $u^2=b^2+1$, and \eqref{unit}
forces $b=\pm i$; if $h=c$, the first coordinate satisfies
$w^2=c^2+1$, and the same lemma forces $c=\pm i$. Both contradict
$C\ge C_0$ and $B\ge C/5$. If $h\ne0,a$, apply
\eqref{explicitFdiff} to $h,a$ with $v=b,w=c$. The two terms
are at most $16/C$ and $0.51(1+9/\sqrt{BC})$, whose sum is
less than one. Thus $h$ is a regular extension. The nonzero
regular extension $4rst$ has modulus at least $ABC$ (each of
$AB,AC,BC$ is large), so it cannot have modulus at most nine.
It follows that $h=0$ or $a$.
The exact one-step identity in Lemma~\ref{Eulerorigins} gives the
representation from the zero origin at $(b,c)$.

Transfer the residue modulo $c$ as in Lemma~\ref{Eulerorigins}:
the minimum at $(a,c)$ is congruent to $\pm1$ or $\pm s$.
Since $|w|\le2C^{3/4}$, the first possibility gives $w=\pm1$.
Write $w=\pm s+\lambda c$ in the second possibility. If
$\lambda=0$, the unit identity forces $a=\pm i$ and the second
coordinate zero. Otherwise $|s|\ge C-2C^{3/4}>0.99C$, so
$A\ge0.97C$ and $B\ge A$. The minimum bound now gives
$|w|^2\le3C$ and $|h|\le4$. Hence $h\ne b,c$. If $h\ne0$,
compare $h,b$ for the pair $a,c$ using \eqref{explicitFdiff}.
The first term is at most $2/C$ and the second at most
$0.51(C+4)/\sqrt{AC}<0.53$; this forces regularity and therefore
$h=0$, as the other extension has modulus at least $ABC$.
Thus the two origin alternatives in Lemma~\ref{Eulerorigins}
hold in the stated numerical range.

For a repeated origin, that alternative requires $a=\pm i$.
The congruence in the proof of Proposition~\ref{Eulerbound}
has modulus at most $10R_{\mathrm{eff}}^2\sqrt C<C$; it is therefore an
equality. If $k=0$,
it gives $j^2+1=0$, which is impossible; if $k=-1$,
it gives $j=0$, the excluded repeated entry. Otherwise
$s/a$ is rational and hence an integer $n$. The Euler
relations give $n\ge1$ and reduce the equality to
\[
 j^2+1-k^2+2nk(k+1)=0,
\]
whose left side is at least $j^2+(k+1)^2>0$.
Thus the repeated-origin case is impossible for an irregular
quadruple.

For two ordinary origins, retain
\[
 Pa+2Qs=L_0c,\qquad
 P=j^2-k^2,\quad Q=k^2+j+k,\quad |L_0|\le14R_{\mathrm{eff}}^2.
\]
If $A/C\le R_{\mathrm{eff}}^{-8}$, then
$|s|\le C/R_{\mathrm{eff}}^4+1$, and hence
\[
 |L_0|\le 2R_{\mathrm{eff}}^2R_{\mathrm{eff}}^{-8}+6R_{\mathrm{eff}}^{-2}+6R_{\mathrm{eff}}^2/C<1.
\]
Thus $L_0=0$. Since
$|s|/A\ge R_{\mathrm{eff}}^4/2$ and $|P|,|Q|\le3R_{\mathrm{eff}}^2$,
the equality $Pa+2Qs=0$ forces $P=Q=0$, which is the
regular case.

We may therefore assume $A/C>R_{\mathrm{eff}}^{-8}$. Since
$C\ge C_0$ and $R_{\mathrm{eff}}=(\log(3C))^4$, this gives
$A>C/R_{\mathrm{eff}}^8>10^6$.
For the third orbit use the common coordinate $y^2=bd+1$ and
transfer its residue modulo $b$ as in Lemma~\ref{Eulerorigins}.
Its minimum satisfies $|y_0|\le2B^{3/4}$ and is congruent to
$\pm1$ or $\pm r$. The first possibility gives a zero origin.
Otherwise, after a sign change, write $y_0=r-\lambda b$.
The bound $|\lambda|\le\sqrt{1+B^{-2}}+2B^{-1/4}<\sqrt2$
forces $\lambda=0$ or a unit. The former gives $h=a$. Its second
coordinate then satisfies $x_0^2=a^2+1$, so \eqref{unit} forces
$a=\pm i$, contrary to $A>100$. For $\lambda=\pm1$ the origin is
one step from zero, as in Lemma~\ref{Eulerorigins}. For any other
unit, the two factors of
$x_0^2-(a-\lambda r)^2=1-\lambda^2$ are nonzero and of modulus
at most two. Hence $|a-\lambda r|\le2$ and
$|y_0|\le(2B+1)/|r|$. Thus its extension satisfies
\[
 |h|\le\frac{(2B+1)^2}{B(AB-1)}+\frac1B
 \le\frac{18}{A}+\frac1B<1,
\]
so it is zero. This supplies the third representation with
$|\ell|\le R_{\mathrm{eff}}$ by Lemma~\ref{effective-solve} at the common
vertex $b$.

Put
\[
 q_C=\frac{C}{2R_{\mathrm{eff}}^4}.
\]
The bounds $AC>C^2/R_{\mathrm{eff}}^8$, $BC\ge C^2/5$ and
$AB>C^2/(5R_{\mathrm{eff}}^8)$ give
\[
 |s|,|t|\ge q_C,\qquad 2|r|-1\ge q_C.
\]
Moreover $s-c=-t$ and $t-c=-s$, while
$|s+c|\ge2C-|t|$ and $|t+c|\ge2C-|s|$ are both larger than
$C/2$ since $|s|,|t|\le\sqrt{C^2+1}$. Thus
$|s\pm c|,|t\pm c|\ge q_C$. The corresponding recurrence
factors after the first step are at least $q_C$ for each orbit.
For the upper bounds, the first steps and the later growth
factors are at most $3C$.
The recurrence for the first two orbits at $c$ consequently gives
\[
 q_C^{|j|}\le |z|\le(3C)^{|j|},
 \qquad
 q_C^{|k|}\le |z|\le(3C)^{|k|}.
\]
Writing
\[
 \vartheta=\frac{\log(3C)}{\log q_C},
\]
we have $\vartheta<1+10^{-95}$. Hence
\[
 1-10^{-95}<\frac{|j|}{|k|}<1+10^{-95}.
\]
If $|k|\le10^6$, integrality gives $|j|=|k|$.
Then $P=0$, and multiplying $2Qs=L_0c$ by $s$ gives
$c\mid2Q$. Since $|2Q|<3\cdot10^{12}<C$, we get $Q=0$,
again the regular case. Thus $|k|>10^6$.

For the third orbit, its first coordinates $r+b$ and $r-b$
are nonzero algebraic integers, hence have modulus at least one.
The recurrence therefore gives
\[
 q_C^{|\ell|-1}\le |y|\le(3C)^{|\ell|}.
\]
Since $y^2=bd+1$, $z^2=cd+1$, $B\ge C/5$ and $D>100C$,
\[
 \frac13<\frac{|y|}{|z|}<2.
\]
Combining this with the two bounds for $|z|$ yields
\[
 1-10^{-8}<\frac{|\ell|}{|k|}
 <1+2\cdot10^{-6}.
\]

The two linear relations at $c$ and $b$ give the matrix
in the proof of Proposition~\ref{Eulerbound}. Here $|L_b|\le14R_{\mathrm{eff}}^2$
by $A\le B$, $|r|\le B+1$ and the bounds on the indices.
If its rows
are independent, their cross product has coordinates at most
$3200R_{\mathrm{eff}}^4$, and $c=a+b+2r$ gives
\[
 C\le2\cdot10^4R_{\mathrm{eff}}^4,
\]
a contradiction.

If the rows are dependent, the exact identity
\[
 L_0=\frac{(P+2Q)V-UQ}{V-U},\quad
 U=k^2-\ell^2,\quad V=k^2+k-\ell
\]
and the displayed index ratios give the following bounds:
$|P|/k^2<3\cdot10^{-95}$, $|Q/k^2-1|<3\cdot10^{-6}$,
$|U|/k^2<5\cdot10^{-6}$, and $|V/k^2-1|<3\cdot10^{-6}$.
In particular $|V-U|/k^2>1-8\cdot10^{-6}$, and
\[
 \left|\frac{L_0}{k^2}-2\right|<10^{-4}.
\]
Substitution into $Pa+2Qs=L_0c$, using
$|P|/k^2<3\cdot10^{-95}$ and $|Q/k^2-1|<3\cdot10^{-6}$,
gives
\[
 \left|\frac sc-1\right|<10^{-3}.
\]
But $s+t=c$ and
\[
 \frac{|t|}{C}
 =\frac{\sqrt{|bc+1|}}{C}>0.44,
\]
a contradiction.
\end{proof}

\subsection{Quantitative descent through a predecessor}

\begin{lemma}[Quantitative common predecessor]\label{effective-common}
If $C\ge C_0$ and $C\ge BR_{\mathrm{eff}}^3$, the two Pell orbits have
origins with the same first coordinate $z_0$, reached from the
actual root at even signed indices. The common extension
$h=(z_0^2-1)/c$ satisfies
\[
 |h|\le(1+4R_{\mathrm{eff}}^{-3})C.
\]
\end{lemma}

\begin{proof}
At a full minimum, Lemma~\ref{min} gives $|w|\le2C^{3/4}$.
If the actual root is at odd index, choose the neighbour of
smaller modulus. The neighbour product identity gives
\[
 |w_+w_-|
 \le |w|^2+C(C+B)
 \le C^2(1+R_{\mathrm{eff}}^{-3}+4C^{-1/2}).
\]
For $C\ge C_0$, $4C^{-1/2}<R_{\mathrm{eff}}^{-3}$, so the chosen neighbour
has modulus at most $(1+R_{\mathrm{eff}}^{-3})C$. The same bound holds if
the minimum itself is selected.

The selected origins $v_a,v_b$ are reached at even indices.
Since the first row of $M_p^{2m}$ is $(1,0)$ modulo $2c$,
\[
 v_a\equiv v_b\pmod{2c}.
\]
If $v_a-v_b=2\xi c$ with $\xi\ne0$, then
$|\xi|\le1+R_{\mathrm{eff}}^{-3}<\sqrt2$, so $\xi$ is a unit.
In this case their distance is $2C$. Neither selected origin can
be a full minimum, since $2C^{3/4}+(1+R_{\mathrm{eff}}^{-3})C<2C$.
The parallelogram identity
then gives
\[
 \left|\frac{v_a}{c}-\xi\right|\le2R_{\mathrm{eff}}^{-3/2},\qquad
 \left|\frac{v_b}{c}+\xi\right|\le2R_{\mathrm{eff}}^{-3/2}.
\]
Let $v_a^*$ and $v_b^*$ denote the neighbours opposite to the
selected origins, and put
\[
 x_a=v_a/c,\quad x_b=v_b/c,\quad
 x_a^*=v_a^*/c,\quad x_b^*=v_b^*/c.
\]
The neighbour product identity in \eqref{neighbours}, together
with $|w|\le2C^{3/4}$ and $B/C\le R_{\mathrm{eff}}^{-3}$,
gives
\[
 x_ax_a^*=-1+\epsilon_a,\qquad
 x_bx_b^*=-1+\epsilon_b,
 \qquad |\epsilon_a|,|\epsilon_b|\le2R_{\mathrm{eff}}^{-3}.
\]
Since $x_a=\xi+O(R_{\mathrm{eff}}^{-3/2})$ and
$x_b=-\xi+O(R_{\mathrm{eff}}^{-3/2})$, with $|\xi|=1$, division
shows explicitly that
\[
 x_a^*=-\xi^{-1}+O(R_{\mathrm{eff}}^{-3/2}),\qquad
 x_b^*=\xi^{-1}+O(R_{\mathrm{eff}}^{-3/2}).
\]
The difference identity $v_+-v_-=2cu$ in \eqref{neighbours}
therefore gives, up to signs,
\[
 u_a=\frac{\xi+\xi^{-1}}2+O(R_{\mathrm{eff}}^{-3/2}),\qquad
 u_b=\frac{\xi+\xi^{-1}}2+O(R_{\mathrm{eff}}^{-3/2}).
\]
The constants in these two error terms are less than $10$.
The trace $\xi+\xi^{-1}$ of a unit in an imaginary quadratic ring
belongs to $\{0,\pm1,\pm2\}$. Since
$10R_{\mathrm{eff}}^{-3/2}<1/2$, a second coordinate within
this distance of $0$ or $\pm1$ must equal that integer: the
difference is an algebraic integer of modulus less than one.
A coordinate within this distance of $\pm1/2$ is impossible:
it cannot equal a nonintegral rational half-integer because it is
an algebraic integer, and twice its difference from that
half-integer would then be a nonzero algebraic integer of modulus
less than one. Consequently both second coordinates
are $\pm1$, or both are zero.

In the first case the full minima have second coordinates $\pm1$.
Their Pell equations force their first coordinates to be $\pm1$.
The selected origins are their neighbours, so
$v_a\equiv\pm s\pmod c$ and $v_b\equiv\pm t\pmod c$.
As $v_a\equiv v_b\pmod c$, we obtain $s\equiv\pm t\pmod c$.
Since $|s|+|t|\le4C/R_{\mathrm{eff}}^{3/2}<C$, this implies
$s=\pm t$ and hence $a=b$, a contradiction.

In the second case $\xi=\pm i$, so $K=\Q(i)$. At the two full
minima the zero second coordinates imply $a h_a=-1$ and
$b h_b=-1$ for their respective extensions $h_a,h_b\in\OK$.
Hence $a,b$ are distinct Gaussian units. Among distinct Gaussian
units, the condition that $ab+1$ is a square leaves only
$\{a,b\}=\{1,-1\}$. After interchanging $a,b$ if necessary,
$(s+it)(s-it)=2$. The two factors are Gaussian integers and their
norms are positive integers whose product is $4$; hence each
factor has modulus at most $2$. It follows that $|s|\le2$ and,
from $s^2=ac+1$ with $a=\pm1$, that $C\le5$, a contradiction.
Thus $v_a=v_b=z_0$.
Preservation of the Pell equations gives the common predecessor,
and the bound for $|z_0|$ yields
$|h|\le ((1+R_{\mathrm{eff}}^{-3})^2C^2+1)/C\le(1+4R_{\mathrm{eff}}^{-3})C$.
\end{proof}

\begin{lemma}[Size of an irregular predecessor]\label{effective-irreg-predecessor}
Suppose $C\ge C_0$, $C\ge BR_{\mathrm{eff}}^3$, and the common predecessor
$h$ is nonzero, distinct from $a,b,c$, and gives an irregular
quadruple. Put
\[
 H=|h|,\qquad X=\max(B,H),\qquad U=\min(A,H).
\]
Then
\[
 C\ge\frac{U^2X^3}{10},\qquad X>R_{\mathrm{eff}}^{1000}.
\]
\end{lemma}

\begin{proof}
Lemma~\ref{effective-common} gives $H\le(1+4R_{\mathrm{eff}}^{-3})C$.
If $H\ge C$, the second largest modulus of the predecessor quadruple
is $C\ge C_0>10^6$, so Lemma~\ref{effective-gap} would
give $H>100C$, impossible. Thus $H<C$. In the ordered predecessor
quadruple the smallest modulus is $U$, the second largest is $X$,
and the largest is $C$.

First prove $X>R_{\mathrm{eff}}^{1000}$. If $X\le R_{\mathrm{eff}}^{1000}$, then $C>100X$.
If also $X\ge3$, apply
Lemma~\ref{effective-baker} to the irregular predecessor.
Writing $L_X=\log(3X)$ and $Y=\log C$, we have
\[
 L_X\le4001\log L_C,\qquad
 J_{\mathrm{bal},X}\le14Y/L_X.
\]
It follows that
\[
 Y\le10^{24}L_X^3\log(16Y/L_X).
\]
Put $Z=16Y/L_X$. Then
\[
 Z\le16\cdot10^{24}L_X^2\log Z
 \le16\cdot10^{24}(4001\log L_C)^2\log Z.
\]
If $Z\ge L_C^2$, the monotonicity of $\log Z/Z$ gives
\[
 1\le32\cdot10^{24}\,4001^2\frac{(\log L_C)^3}{L_C^2}<1,
\]
a contradiction. Thus $Z<L_C^2$, so $\log Z<2\log L_C$ and
\[
 Y<2\cdot10^{24}\,4001^3(\log L_C)^4
   <2\cdot10^{35}(\log L_C)^4.
\]
For $L_C\ge10^{100}$ the right side is smaller than
$L_C-\log3=Y$.
If $X<3$, the small-$C$ part of Lemma~\ref{effective-baker}
gives the same contradiction. Hence $X>R_{\mathrm{eff}}^{1000}$.
Now $X>10^6$, so the numerical gap lemma applies to the predecessor
quadruple and gives $C\ge U^2X^3/10$, as required.
\end{proof}

\begin{lemma}[Exclusion of an irregular common predecessor]
\label{effective-irreg-exclusion}
Under the hypotheses of Lemma~\ref{effective-irreg-predecessor},
the common predecessor cannot be irregular.
\end{lemma}

\begin{proof}
Put $H=|h|$, $X=\max(B,H)$ and $U=\min(A,H)$.
By Lemma~\ref{effective-irreg-predecessor},
\[
 C\ge U^2X^3/10,\qquad X>R_{\mathrm{eff}}^{1000}.
\]
Let $f_a,f_b$ be the smaller regular extensions of
$\{a,h,c\}$ and $\{b,h,c\}$. Orient the two signed indices
as in Lemma~\ref{irregprev}, so that \eqref{auxcong} holds.
Neither index is zero, because $D>100C$ and $H\le(1+4R_{\mathrm{eff}}^{-3})C$.

\proofstep{Case 1. $AH\ge R_{\mathrm{eff}}^4$}The sum and product formulas
for regular extensions give, uniformly for $p=a,b$,
\[
 f_p=\frac{c}{4ph}(1+\varepsilon_p),\qquad
 |\varepsilon_p|\le20R_{\mathrm{eff}}^{-4},
\]
To verify the error bound, put $P=|p|$. The sum, divided by
$4pch$, differs from one by at most $1/(PH)$, since $P,H\le X$
and $X/C\le10/X^2$. The product, divided by $c^2$, differs
from one by at most $10X/C$. The larger root is first at least
$PC H$ in modulus and the smaller root at most $2C/(PH)$;
subtraction of the smaller root from the sum changes the relative
error by at most $1/(PH)^2$. Division then gives
$|\varepsilon_p|\le20R_{\mathrm{eff}}^{-4}$.

The auxiliary congruence \eqref{auxcong} has the form
$c\mid S$, where
\[
 S=(2m^2+m)a-(2n^2+n)b+(m-n)h-mf_a+nf_b.
\]
Using $C\ge U^2X^3/10$ and $X>R_{\mathrm{eff}}^{1000}$ gives
\[
 \frac{|S|}{C}
 \le100\frac{R_{\mathrm{eff}}^2}{X^2}+\frac{2R_{\mathrm{eff}}}{AH}<1.
\]
Thus $S=0$. Multiplying by $4ah/c$ and using the estimates
for $f_a,f_b$ yields
\[
 \left|m-n\frac ab\right|\le10^3R_{\mathrm{eff}}^{-3}.
\]
In particular $|m|\le|n|$.

For $1\le|v|\le R_{\mathrm{eff}}$, the Binet formula on the two signed
orbits has relative error at most $10^3R_{\mathrm{eff}}^{-4}$:
\[
 V_{2v}^{(p)}=
 \begin{cases}
 z_0(4pc)^v(1+\epsilon_{p,v}),&v>0,\\[2mm]
 -\dfrac{z_0}{4ph}(4pc)^{|v|}
       (1+\epsilon_{p,v}),&v<0,
 \end{cases}
 \qquad |\epsilon_{p,v}|\le10^3R_{\mathrm{eff}}^{-4}.
\]
Here is a numerical verification. Choose $\sqrt{pc}$ so that
$s_p/\sqrt{pc}=\sqrt{1+1/(pc)}$ is near one. With $z_0^2=ch+1$,
the identity $2s_pu_pz_0=p+c+h+2pch-f_p$ gives
\[
 \left|\frac{s_pu_pz_0}{pch}-1\right|\le\frac{2}{PH}.
\]
The factors $s_p/\sqrt{pc}$ and $z_0^2/(ch)$ differ from one
by at most $1/(PC)$ and $1/(CH)$. Hence the initial Binet
coefficients satisfy
$\alpha=2z_0(1+\eta)$ and
$\beta=-z_0(1+\eta')/(2ph)$ with
$|\eta|,|\eta'|\le20R_{\mathrm{eff}}^{-4}$; for the latter use
$\alpha\beta=1-c/p$. Also $\lambda_p^2/(4pc)$ differs from
one by at most $3/(PC)$. Raising it to powers of modulus at
most $R_{\mathrm{eff}}$ incurs relative error at most $10R_{\mathrm{eff}}/C$. The ratio of
the nondominant to the dominant term in the negative direction
is at most $10PH/(PC)^2\le10X/C^2$; in the positive direction
it is even smaller. These bounds imply the stated relative
error, including for the first step in each direction.

Comparing the moduli for the four sign choices, the cases
$m,n$ of the same sign with $|m|<|n|$, the case $m<0<n$,
and the case $m>0>n$ with $|m|<|n|$ give ratios respectively
at most
\[
 \frac1{BC},\qquad \frac1{R_{\mathrm{eff}}^3},\qquad \frac{20}{X^2},
\]
all less than one. If $m=-n>0$, the preceding approximation
gives $|a/b+1|\le10^3R_{\mathrm{eff}}^{-3}$, and the ratio of the two
Binet moduli is at least $2BH>1$. Therefore $m=n$.

The exact equality $S=0$ now gives
\[
 \frac{f_a-f_b}{a-b}=2m+1.
\]
For $|u|\le1/A$, put
\[
 \phi_{c,h}(u)=\sqrt{(1+u/c)(1+u/h)},\qquad
 \psi_{c,h}(u)=\frac{\phi_{c,h}(u)-1}{u}.
\]
The direction of the complex derivative must also be controlled.
Indeed $|u/h|\le R_{\mathrm{eff}}^{-4}$, $|u/c|\le C^{-1}$ and $H/C\le10/X^2$.
With the branches near one we have $|\phi_{c,h}(u)-1|\le3R_{\mathrm{eff}}^{-4}$, whence
$|\phi_{c,h}(u)^{-3}-1|\le20R_{\mathrm{eff}}^{-4}$. The exact identity
$\phi_{c,h}''(u)=-(1/c-1/h)^2/(4\phi_{c,h}(u)^3)$ and
$\psi_{c,h}'(u)=\int_0^1 x\phi_{c,h}''(xu)\,\dd x$ give
\[
 \psi_{c,h}'(u)=-\frac{1+\eta(u)}{8h^2},\qquad |\eta(u)|\le100R_{\mathrm{eff}}^{-4}.
\]
This is a uniform complex relative-error estimate, so integration
along the segment between $1/a$ and $1/b$ cannot cancel the main
term. Put $S_0=\sqrt{1+1/(ch)}$. The exact expression in
Lemma~\ref{irregprev} gives
\[
 \frac{f_a-f_b}{a-b}=1-2ch(S_0-1)
 -\frac{cS_0}{4abh}(1+\eta_0),\qquad |\eta_0|\le100R_{\mathrm{eff}}^{-4}.
\]
Since $|1-2ch(S_0-1)|\le1/(CH)$ and $|S_0-1|\le1/(CH)$,
it follows that
\[
 \left|\frac{f_a-f_b}{a-b}\right|\ge\frac{C}{10ABH}.
\]
Since $ABH\le UX^2$, the bound $C\ge U^2X^3/10$ gives
$C/(ABH)\ge UX/10\ge X/10$. Hence the last display is at least
$X/100>10R_{\mathrm{eff}}$, contradicting \eqref{fdiff1}, whose right side is at most $2R_{\mathrm{eff}}+1$.

\proofstep{Case 2. $AH<R_{\mathrm{eff}}^4$}Then $A,H\le R_{\mathrm{eff}}^4$ and
$X=B>R_{\mathrm{eff}}^{1000}$. The smaller extension $f_a$ satisfies
$|f_a/c|\le2$ and, with $y=f_a/c$,
\[
 \left|y^2-(4ah+2)y+1\right|\le20R_{\mathrm{eff}}^8/C.
\]
Also $|f_b/c|\le1/(BH)$ by the sum and product argument
for $f_b$, since $BH\ge B>R_{\mathrm{eff}}^{1000}$ and $B/C\le10/B^2$.
Dividing \eqref{auxcong} by $c$
gives an $\xi\in\OK$ with
\[
 |\xi+my|\le100R_{\mathrm{eff}}/B.
\]
Since $C\ge B^3/10$, $B>R_{\mathrm{eff}}^{1000}$ and $|m|\le R_{\mathrm{eff}}$,
write $\delta=\xi+my$. The identity for $y$ gives
\[
 \left|\xi^2+(4ah+2)m\xi+m^2\right|
 \le\frac{200R_{\mathrm{eff}}^{10}}{B^3}
      +\frac{600R_{\mathrm{eff}}^{10}}B+\frac{10^4R_{\mathrm{eff}}^2}{B^2}<1.
\]
Thus this algebraic integer is zero, and
\[
 (\xi+(2ah+1)m)^2=4m^2ah(ah+1).
\]
If $ah+1\ne0$, division by $2m$ and by a square root of
$ah+1$ gives a square root of $ah$ in $K$; the unit
identity \eqref{unit} is then contradicted. If $ah=-1$,
then $A=H=1$ and $f_a=a+h-c$. Remove the multiple $mc$
from $S$ in \eqref{auxcong}. The remaining expression has modulus
at most $10R_{\mathrm{eff}}^2B+R_{\mathrm{eff}}C/B<C$, by $C\ge B^3/10$ and $B>R_{\mathrm{eff}}^{1000}$.
It is divisible by $c$, hence zero. Therefore
\[
 |nf_b|\le10R_{\mathrm{eff}}^2B.
\]
But $|f_b|\ge C/(5B)\ge B^2/50$, contradicting
$B>R_{\mathrm{eff}}^{1000}$ and $n\ne0$.
\end{proof}

For later use, the estimate for the smaller extension in
\eqref{smalle} has the following explicit form. If
$AB>R_{\mathrm{eff}}^4$ and $B/C\le R_{\mathrm{eff}}^{-3}$, then the sum and product formulas
give
\[
 e+e'=4abc(1+\eta_1),\qquad
 ee'=c^2(1+\eta_2),\qquad
 |\eta_1|,|\eta_2|\le10R_{\mathrm{eff}}^{-3}.
\]
Since $|e|\le|e'|$, first
$|e'|\ge|e+e'|/2\ge1.9AB C$, whence
$|e|\le0.58C/(AB)$. It follows that
$|e|/|e+e'|\le0.15/(A^2B^2)$, so
$3.9ABC\le|e'|\le4.1ABC$. The product estimate now gives
\[
 \frac{C}{5AB}\le|e|\le\frac{C}{3AB}.
\]
The same calculation applies to $f_p$ for the triple
$\{p,h,c\}$ whenever $|p|\,|h|\ge R_{\mathrm{eff}}^4$ and
$\max(|p|,|h|)/C\le10R_{\mathrm{eff}}^{-2000}$.

\begin{lemma}[Explicit Type II coefficient bounds]\label{effective-typeII}
In the range $C\ge C_0$ and $C\ge BR_{\mathrm{eff}}^3$, every distinct
nonzero regular common predecessor leads to
\[
 C<10^7R_{\mathrm{eff}}^{70}.
\]
The same bound holds if the common predecessor is repeated.
\end{lemma}

\begin{proof}
First let the common predecessor be distinct and nonzero. The
exact identities in the proof of Lemma~\ref{linprev} give
\eqref{linearprev}, with $m,n\notin\{0,1\}$. If $m=n$,
then $c\mid2m(m-1)(a-b)$, a nonzero element of modulus at most
$8R_{\mathrm{eff}}^2B<C$. Hence $k\ne0$. In particular
\[
 |k|\le2R_{\mathrm{eff}},\qquad |U_1|,|V_1|\le4R_{\mathrm{eff}}^2.
\]
If $AB\le R_{\mathrm{eff}}^4$, then $A,B\le R_{\mathrm{eff}}^4$ and $|e|\le2C$ by
Lemma~\ref{effective-common}. Consequently $|\kappa|\le5R_{\mathrm{eff}}$.
If $ab=-1$, the congruence in Lemma~\ref{linprev} has a
nonzero divisible expression of modulus at most $8R_{\mathrm{eff}}^2<C$,
so this case is impossible (its vanishing would force $b/a=1$).
Otherwise put $u=U_1a+V_1b$ and $v=u-k(a+b)$. The quadratic
in $c$ has coefficients
\[
 (k+\kappa)^2-4k\kappa(ab+1),\quad
 2(k+\kappa)v-4ku(ab+1),\quad v^2-4k^2(ab+1).
\]
Here $|u|\le8R_{\mathrm{eff}}^6$, $|v|\le12R_{\mathrm{eff}}^6$, and $|ab+1|\le2R_{\mathrm{eff}}^4$.
All three coefficients are at most $500R_{\mathrm{eff}}^{12}$ in modulus.
Its leading coefficient is nonzero by the unit argument in
Lemma~\ref{linprev}; the Cauchy root bound gives $C<R_{\mathrm{eff}}^{15}$.

Suppose $AB>R_{\mathrm{eff}}^4$. The larger extension has modulus at least
$1.9ABC>2C$, by the explicit regular-extension estimate above,
so the common predecessor, of modulus at most $2C$, is the
smaller one. From the linear relation and $\mathcal E\le C/(3AB)$ we have
\[
 |\kappa|
 \le\frac{2R_{\mathrm{eff}}\mathcal E+4R_{\mathrm{eff}}^2(A+B)}{C}
 \le\frac{2R_{\mathrm{eff}}}{3AB}+\frac{8R_{\mathrm{eff}}^2B}{C}
 <\frac{2}{R_{\mathrm{eff}}^3}+\frac8R_{\mathrm{eff}}<1.
\]
Thus $\kappa=0$. If $V_1=0$ or $U_1=0$, the exact expressions
in Lemma~\ref{linprev} give $e=4n^2a$ or $e=4m^2b$,
respectively. The unit identity applied to $ae+1$ or $be+1$
excludes both. Hence
\[
 e=\mu a+\nu b,\qquad
 \mu=U_1/k,\quad \nu=V_1/k,\quad
 \frac1{2R_{\mathrm{eff}}}\le|\mu|,|\nu|\le4R_{\mathrm{eff}}^2.
\]
The explicit version of \eqref{smalle} gives
\[
 \frac{C}{5AB}\le \mathcal E=|e|\le\frac{C}{3AB},
 \qquad 3AB\mathcal E\le C\le5AB\mathcal E.
\]
Let $g$ be the second regular predecessor. From
\[
 cg=(a+b-e)^2-4(ab+1)
\]
we obtain
\[
 |g|\le\frac{(A+B+\mathcal E)^2+4AB+4}{3AB\mathcal E}.
\]

If $g\ne0$ and $A\le \mathcal E$, then
\[
 \frac{\mathcal E}{B}\le8R_{\mathrm{eff}}^2,\qquad \frac{B}{\mathcal E}\le10R_{\mathrm{eff}}^3,
 \qquad A|g|\le3000R_{\mathrm{eff}}^7.
\]
Indeed $(A+B+\mathcal E)^2/(B\mathcal E)\le4B/\mathcal E+4+\mathcal E/B$ when $A\le B,\mathcal E$;
the stated bound has ample room. Since $A,|g|\ge1$, both
are at most $R_{\mathrm{eff}}^8$. Substituting $e=\mu a+\nu b$ into
\eqref{polya} gives the coefficients, in descending order,
\begin{align*}
 p_2&=4ag\nu-(1-\nu)^2,\\
 p_1&=4g\mu a^2+2g(1+\nu)-2(1-\mu)(1-\nu)a+4a,\\
 p_0&=2g(1+\mu)a-g^2-(1-\mu)^2a^2+4.
\end{align*}
This polynomial is nonzero by the rational-root and constant-term
argument in Lemma~\ref{ordinary}; its quadratic coefficient may
vanish. Multiply the polynomial by $k^2$ to obtain coefficients
in $\OK$. Each has modulus at most $200R_{\mathrm{eff}}^{28}$ by the displayed
bounds on $A,|g|,\mu,\nu,k$. The actual leading coefficient of
this nonzero polynomial has modulus at least one. Hence
\[
 B\le201R_{\mathrm{eff}}^{28}<R_{\mathrm{eff}}^{29},\qquad \mathcal E\le8R_{\mathrm{eff}}^{31},
\]
and $C\le5AB\mathcal E<40R_{\mathrm{eff}}^{68}$.

If $g\ne0$ and $\mathcal E<A$, then
\[
 \frac BA\le10R_{\mathrm{eff}}^3,\qquad \mathcal E|g|\le40R_{\mathrm{eff}}^3.
\]
Thus $\mathcal E,|g|\le R_{\mathrm{eff}}^8$. Write $U=U_1$, $V=V_1$ and
$T=ke-V(e+g)$. Substituting $b=(ke-Ua)/V$ into the exact
regularity equation for $a,b,e,g$ and clearing $V^2$ gives
\begin{align*}
 p_2&=(U+V)^2+4UVeg,\\
 p_1&=2(V-U)T-4Vke(eg+1),\\
 p_0&=T^2-4V^2(eg+1).
\end{align*}
These are algebraic integers; $p_2\ne0$ by
Lemma~\ref{ordinary}. Since $|T|\le10R_{\mathrm{eff}}^{10}$, $|eg+1|\le2R_{\mathrm{eff}}^{16}$,
and $|U|,|V|\le4R_{\mathrm{eff}}^2$, each coefficient is at most $1000R_{\mathrm{eff}}^{27}$
in modulus. The Cauchy bound gives
\[
 A<R_{\mathrm{eff}}^{28},\qquad B\le10R_{\mathrm{eff}}^3A<10R_{\mathrm{eff}}^{31},\qquad C<50R_{\mathrm{eff}}^{67}.
\]

If $g=0$, the factorization in the proof of
Lemma~\ref{ordinary} has two nonzero algebraic-integer factors
whose product is $k^2$. Each has modulus at most $4R_{\mathrm{eff}}^2$.
The coefficient determinant is a nonzero integer, so
\[
 A,B\le32R_{\mathrm{eff}}^4,\qquad \mathcal E\le256R_{\mathrm{eff}}^6,
\]
by Cramer's rule, using $|m-1|,|n-1|\le2R_{\mathrm{eff}}$; consequently
$C<2\cdot10^6R_{\mathrm{eff}}^{14}$.

For a repeated predecessor, the repeated element is $\pm i$ by
\eqref{unit}. It cannot be $c$, and if it is $b$ then $A=B=1$,
so we may interchange $a,b$. Thus $h=a=\pm i$, and the exact
relation for $ne$ in Lemma~\ref{repeat} applies, with $n\ne0$.
If $B\le R_{\mathrm{eff}}^4$, the two regular
extensions of $\{a,b,c\}$ have sum of modulus at least
$1.9C$ and product of modulus at most $2C^2$. Thus
$\mathcal E=|e|\le2.2C$, and the relation for $ne$ gives
$|\kappa|\le5R_{\mathrm{eff}}$. Writing
\[
 A_0=(n-2m^2)a+(2n^2+n)b,\qquad
 T_0=2(m^2a-n^2b),
\]
the equation obtained from regularity, after multiplication by $n^2$,
is
\[
 [T_0-(n+\kappa)c]^2
 =4(ab+1)(ncA_0+n\kappa c^2+n^2).
\]
Thus its coefficients as a quadratic in $c$ are
\begin{align*}
 \alpha&=(n+\kappa)^2-4n\kappa(ab+1),\\
 \beta&=-2(n+\kappa)T_0-4n(ab+1)A_0,\\
 \gamma&=T_0^2-4n^2(ab+1).
\end{align*}
They are algebraic integers. Since $|a|=1$, $B\le R_{\mathrm{eff}}^4$,
$|m|,|n|\le R_{\mathrm{eff}}$, and $|\kappa|\le5R_{\mathrm{eff}}$,
we have
\[
 |A_0|,|T_0|\le4R_{\mathrm{eff}}^6,
 \qquad |ab+1|\le2R_{\mathrm{eff}}^4.
\]
Consequently $|\alpha|,|\beta|,|\gamma|\le100R_{\mathrm{eff}}^{12}$.
The leading coefficient is nonzero by the unit argument in
Lemma~\ref{linprev}. The Cauchy root bound therefore gives
$C<R_{\mathrm{eff}}^{15}$.
If $B>R_{\mathrm{eff}}^4$, then the same relation and
$\mathcal E\le C/B$ give
\[
 |\kappa|\le R_{\mathrm{eff}}/B+3R_{\mathrm{eff}}^2/C+3R_{\mathrm{eff}}^2B/C<1,
\]
so $\kappa=0$, and
\[
 e=\mu a+\nu b,\qquad |\mu|\le3R_{\mathrm{eff}}^2,\quad
 1\le|\nu|\le3R_{\mathrm{eff}}.
\]
Here $B-3R_{\mathrm{eff}}^2\le \mathcal E\le3R_{\mathrm{eff}}B+3R_{\mathrm{eff}}^2$, so $B/\mathcal E\le2$ and
$\mathcal E/B\le4R_{\mathrm{eff}}$. The smaller regular extension is distinct from $0,a,c$ by
these bounds and $\mathcal E\le C/(3B)$. It cannot equal $b$, since then
$b^2+1$ is a square, forcing $b=\pm i$ by \eqref{unit}.
The product formula and $C\ge3B\mathcal E$ give $|g|\le20R_{\mathrm{eff}}$. If $g\ne0$, vanishing of its quadratic coefficient
$4ag\nu-(1-\nu)^2$ would force $\nu=\pm1$; since
$\nu=2n+1$ and $n\ne0$, this gives $n=-1$, $ag=-1$,
and the constant coefficient
$-((\mu-1)a+a^{-1})^2\ne0$.
Thus the polynomial in $b$ is nonzero. If $g=0$, use the
direct regularity equation, with quadratic coefficient
$4n^2\ne0$. In both cases clear the denominators by multiplying
by $n^2$. The preceding explicit coefficient formulas with
$A=1$, $|g|\le20R_{\mathrm{eff}}$, $|\mu|\le3R_{\mathrm{eff}}^2$ and $|\nu|\le3R_{\mathrm{eff}}$ show
that every resulting integral coefficient has modulus at most
$10^4R_{\mathrm{eff}}^6$. The Cauchy bound gives $B<R_{\mathrm{eff}}^7$, then $\mathcal E<4R_{\mathrm{eff}}^8$,
and $C<20R_{\mathrm{eff}}^{15}$.
All cases imply the stated common bound.
\end{proof}

\subsection{The balanced range}

\begin{lemma}[Explicit quadratic rigidity]\label{effective-rigidity}
Suppose the triple is non-Euler, $C\ge C_0$, $B>C/R_{\mathrm{eff}}^3$,
and $X^2-2qX+1$ is irreducible over $K$. If
\[
 c\mid Lt+R_0+R_1s,\qquad
 |L|,|R_0|,|R_1|\le100R_{\mathrm{eff}}^5,
\]
then $L=R_0=R_1=0$.
\end{lemma}

\begin{proof}
By \eqref{effective-small-general}, the nonzero smaller regular
extension satisfies $A\mathcal E\le10R_{\mathrm{eff}}^3$. Thus $A,\mathcal E\le10R_{\mathrm{eff}}^3$ and
$|q|\le4R_{\mathrm{eff}}^{3/2}$.
Also
\[
 |s|\le4R_{\mathrm{eff}}^{3/2}\sqrt C,\qquad |t|\le2C.
\]
Put $\mathcal W=R_0+R_1s$ and write $Lt+\mathcal W=\xi c$.
Then
\[
 |\mathcal W|\le500R_{\mathrm{eff}}^{13/2}\sqrt C,\qquad |\xi|\le201R_{\mathrm{eff}}^5.
\]
Substitution in \eqref{qconic} gives
\[
 (\xi^2-2qL\xi+L^2)c^2
 +[2(qL-\xi)\mathcal W-L^2(a+e)]c+\mathcal W^2-L^2=0.
\]
Consequently
\[
 |\xi^2-2qL\xi+L^2|
 \le\frac{10^7R_{\mathrm{eff}}^{13}}{\sqrt C}<1.
\]
This algebraic integer is zero. Irreducibility forces $L=\xi=0$.
Then $R_0+R_1s=0$; since $|s|\ge\sqrt{C-1}$ and
$|R_0|,|R_1|\le100R_{\mathrm{eff}}^5$, we get $R_1=R_0=0$.
\end{proof}

We record the quantitative origin reduction used here.
\proofstep{The $(b,c)$ minimum}At a minimum of the $(b,c)$ orbit, Lemma~\ref{min} and
$B>C/R_{\mathrm{eff}}^3$ give
\[
 |h|\le10R_{\mathrm{eff}}^{3/2}.
\]
This minimum cannot have $h=b$: its second coordinate would satisfy
$u^2=b^2+1$, and \eqref{unit} would force $b=\pm i$.
It cannot have $h=c$: its first coordinate would satisfy
$w^2=c^2+1$, and the same lemma would force $c=\pm i$.
Both contradict $B>C/R_{\mathrm{eff}}^3$ and $C\ge C_0$.
If $h\ne0,a$, apply \eqref{explicitFdiff} to the pair $b,c$
and the two extensions $h,a$. The right side is at most
\[
 2R_{\mathrm{eff}}^{9/2}/C+20R_{\mathrm{eff}}^{9/2}/C<1,
\]
using $|h-a|/(HA)\le2$ and $H,A\le10R_{\mathrm{eff}}^3$.
Hence $\Phi_{b,c}(h)=\Phi_{b,c}(a)$ and $h$ is one of the two regular extensions
$e,e'$ of $\{a,b,c\}$. Since $AB>C/R_{\mathrm{eff}}^3$,
\eqref{effective-small-general} applies and gives
$|e+e'|\ge3ABC$, hence
$|e'|\ge|e+e'|/2\ge1.5ABC>10R_{\mathrm{eff}}^{3/2}$.
Thus the bounded minimum cannot be $e'$, and must be $e$.
The possible origins are therefore $0,a,e$.

\proofstep{The $(a,c)$ minimum}For the $(a,c)$ orbit, assume first that the quadratic is
irreducible. The residues of a minimum are, up to sign,
$1,s,z_*,t$. The first three have modulus at most
$10R_{\mathrm{eff}}^{3/2}\sqrt C$, so their congruences lift to equalities.
If the residue is $t$, write $t=\xi c+\delta$ with
$|\xi|\le2$ and $|\delta|\le2C^{3/4}$. Substitution in
\eqref{qconic}, followed by division by $c^2$, gives
\[
 |\xi^2-2q\xi+1|
 \le100R_{\mathrm{eff}}^{3/2}C^{-1/4}<1.
\]
This algebraic integer is zero, contradicting irreducibility.
Thus the only origins are $0,a,e$ (with $a$ possible only
when $a=\pm i$). This justifies using the five origin
comparisons in the preceding section quantitatively.

\proofstep{The five-origin comparison}For irreducible $X^2-2qX+1$, every coefficient in the five
origin comparisons in Section~\ref{balanced} is at most $100R_{\mathrm{eff}}^5$:
use $A,\mathcal E\le10R_{\mathrm{eff}}^3$, $|q|\le4R_{\mathrm{eff}}^{3/2}$, and $|j|,|k|\le R_{\mathrm{eff}}$.
The rigidity lemma makes the coefficient comparisons exact.
For the parity argument in that section, neither $t$ nor $-t$
can be congruent to $1$ or $z_*$ (up to sign), since the same
substitution in \eqref{qconic} would give a root of the quadratic
in $K$: these small residues have modulus at most
$10R_{\mathrm{eff}}^{3/2}\sqrt C<2C^{3/4}$. Thus the parity contradiction and
\eqref{lastmatch} apply exactly as written. The only remaining
irreducible case is $q=0$, $K\ne\Q(i)$. There the equations give
$e=-a$, $b=-c$, $A=\mathcal E=1$, and $j^2=2(k+1)$ with $k\ge3$ and
$|j|\le k$. The left coordinate is at most
$2\sqrt C(3\sqrt C)^{|j|}$. The right coordinate has first
step $2cr-z_*$, of modulus at least $C^{3/2}$, and initial
coordinate of modulus at most $2\sqrt C$. Each later growth
factor is at least $C/2$. Hence its modulus is at least
$C^{3/2}(C/2)^{k-1}$. This exceeds the left bound, since
$(6/\sqrt C)^k<1$ for $C\ge C_0$, $k\ge3$.

\proofstep{The Gaussian case}In the reducible case we have $q=0$ and $K=\Q(i)$. The argument
of Section~\ref{gauss} is numerical as follows. If $a=\pm1$,
the product $(r+is)(r-is)=2$ gives $|s|\le2$, so $C\le5$.
Otherwise $a=e=\pm i$ and $t=s^2\equiv1\pmod c$.
The minimum residues are $\pm1,\pm s$, and their moduli together
with $|w|\le2C^{3/4}$ give equality up to sign. Thus the left
origins are $0,a$; the right origins are $0,a$ by the numerical
reduction at $(b,c)$ above. The congruences in the Gaussian
argument have differences of modulus at most
$20R_{\mathrm{eff}}^2+8R_{\mathrm{eff}}\sqrt C<C$, so lift to equalities. The reflection
of the signed right index is allowed by Lemma~\ref{effective-solve}.
The exact Chebyshev argument in Section~\ref{gauss} then gives
\[
 C=|h|\le \frac{k^2(k+1)^2}{45}\le R_{\mathrm{eff}}^4,
\]
a contradiction.

\Needspace{8\baselineskip}
\section{Proof of Theorem~\ref{main}}\label{sec:mainproof}

\begin{proof}
Suppose $C\ge C_0$. Lemma~\ref{effective-gap} gives $D>100C$,
and Lemma~\ref{effective-solve} supplies the index bound $R_{\mathrm{eff}}$.
Euler triples are excluded by Proposition~\ref{effective-euler}.

If the triple is non-Euler and $C\ge BR_{\mathrm{eff}}^3$, use
Lemma~\ref{effective-common}. When the common predecessor is zero,
its origins are $(1,1)$ up to signs and index reversal, so that
Proposition~\ref{effective-typeI} applies: if $B\le C^{5/6}$,
use the first alternative; otherwise $1\le|e|\le10C/(AB)$ by
\eqref{effective-small-general}, giving $A\le10C^{1/6}$ and the
second alternative. Either yields $J_{\mathrm{orb}}>C^{1/12}/10^6>R_{\mathrm{eff}}$.
If the common predecessor is repeated or distinct and regular,
Lemma~\ref{effective-typeII} gives $C<10^7R_{\mathrm{eff}}^{70}<C$, a
contradiction. The distinct nonzero irregular case is excluded by
Lemmas~\ref{effective-irreg-predecessor} and
\ref{effective-irreg-exclusion}.

If the triple is non-Euler and $C<BR_{\mathrm{eff}}^3$, use the numerical origin
reduction in the balanced range. For an irreducible quadratic,
Lemma~\ref{effective-rigidity} and the exact comparisons exclude
all origins. For a reducible quadratic, the Gaussian argument
following that lemma gives $C\le R_{\mathrm{eff}}^4<C$. Both cases contradict $C\ge C_0$. Therefore $C<C_0$, proving
Theorem~\ref{main}.
\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Proof of Corollary~\ref{largest}]
Theorem~\ref{main} and Lemma~\ref{effective-solve} give
\[
 \log D<8\cdot10^{326}<10^{327}.
\]
For each entry $\alpha$ of the quadruple we have
\[
 |\operatorname{Tr}_{K/\Q}(\alpha)|\le 2D,\qquad
 |N_{K/\Q}(\alpha)|\le D^2.
\]
The trace and norm are rational integers. Hence, as $K$ varies,
only finitely many polynomials
$X^2-\operatorname{Tr}_{K/\Q}(\alpha)X+N_{K/\Q}(\alpha)$
can occur. Their roots form a finite set containing every entry
of every irregular quadruple.
\end{proof}

\section{Proof of Corollary~\ref{fields}}\label{sec:fieldproof}

\begin{proof}
Choose a square root of $uv+1$ for each of the six pairs
$\{u,v\}$ of the quadruple. If $a$ and these six roots were
rational, then $b,c,d$ would also be rational, since $a\ne0$.
The four entries would be integers of the same sign. Indeed,
four distinct nonzero integers of both signs contain a pair
with product at most $-2$. Changing all signs if necessary,
we obtain a quadruple of positive integers. By
Theorem~\ref{integer-regularity} it is regular, a contradiction.

We may therefore choose $\alpha\notin\Q$ among $a$ and the six
roots. Since $|uv|\le CD$ for every pair and $A^2\le CD$, we
have $|\alpha|^2\le CD+1$. Now $\alpha-\bar\alpha$ is a nonzero
integral multiple of $\sqrt{\Delta_K}$. Hence
\[
 |\Delta_K|\le|\alpha-\bar\alpha|^2
 \le4|\alpha|^2\le4(CD+1)\le8CD.
\]
By Theorem~\ref{main} and Lemma~\ref{effective-solve},
\[
 \log|\Delta_K|\le\log 8+\log C+\log D
 <\log 8+10^{100}+8\cdot10^{326}<10^{327}.
\]
Since the discriminant determines $K$, the result follows.
\end{proof}

\section*{Acknowledgements}

The author used OpenAI's ChatGPT to discuss the proof, check estimates
and references, and draft and revise parts of the manuscript. The author
has checked all the arguments and takes full responsibility for the paper.


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt plus 1pt}
\setlength{\parsep}{0pt}

\bibitem{AbuMuriefah}
F. S. Abu Muriefah and A. Al-Rashed, Some Diophantine quadruples
in the ring $\Z[\sqrt{-2}]$, Math. Commun. \textbf{9} (2004),
no.~1, 1--8.

\bibitem{Adzaga}
N. Ad\v{z}aga, On the size of Diophantine $m$-tuples in imaginary
quadratic number rings, Bull. Math. Sci. \textbf{11} (2021), no.~1,
1950020.

\bibitem{AdzagaFilipinFranusic}
N. Ad\v{z}aga, A. Filipin and Z. Franu\v{s}i\'c, On the extensions of
the Diophantine triples in Gaussian integers, Monatsh. Math.
\textbf{197} (2022), 535--563.

\bibitem{Arkin}
J. Arkin, V. E. Hoggatt, Jr. and E. G. Straus, On Euler's solution
of a problem of Diophantus, Fibonacci Quart. \textbf{17} (1979),
333--339.

\bibitem{BakerDavenport}
A. Baker and H. Davenport, The equations $3x^2-2=y^2$ and
$8x^2-7=z^2$, Quart. J. Math. Oxford Ser. (2) \textbf{20} (1969),
129--137.

\bibitem{BW}
A. Baker and G. W\"ustholz, Logarithmic forms and group varieties,
J. Reine Angew. Math. \textbf{442} (1993), 19--62.

\bibitem{Bayad}
A. Bayad, A. Filipin and A. Togb\'e, Extension of a parametric family
of Diophantine triples in Gaussian integers, Acta Math. Hungar.
\textbf{148} (2016), no.~2, 312--327.

\bibitem{CipuFujita}
M. Cipu and Y. Fujita, On the length of $D(\pm1)$-tuples in
imaginary quadratic rings, Bull. Lond. Math. Soc. \textbf{56} (2024),
274--287.

\bibitem{CipuFujita2026}
M. Cipu and Y. Fujita, Searching for $D(\pm1)$-quintuples in
imaginary quadratic fields, Monatsh. Math. \textbf{211} (2026),
679--704.

\bibitem{DujellaGaussian}
A. Dujella, The problem of Diophantus and Davenport for Gaussian
integers, Glas. Mat. Ser. III \textbf{32} (1997), 1--10.

\bibitem{Dujella2004}
A. Dujella, There are only finitely many Diophantine quintuples,
J. Reine Angew. Math. \textbf{566} (2004), 183--214.

\bibitem{DujellaNT}
A. Dujella, Number Theory, \v{S}kolska knjiga, Zagreb, 2021.

\bibitem{DujellaPetho}
A. Dujella and A. Peth\H{o}, A generalization of a theorem of Baker
and Davenport, Quart. J. Math. Oxford Ser. (2) \textbf{49} (1998),
291--306.

\bibitem{DujellaSlijepcevicEuler}
A. Dujella and S. Slijep\v{c}evi\'c, Regularity criteria and an
effective bound for irregular extensions of Euler triples, preprint,
\href{https://hexagonmath.org/2611.00431v2}{Hexagon 2611.00431v2}
(2026).

\bibitem{DujellaSlijepcevicNonEuler}
A. Dujella and S. Slijep\v{c}evi\'c, Non-existence of non-Eulerian
irregular Diophantine quadruples, preprint,
\href{https://hexagonmath.org/2611.00666v1}{Hexagon 2611.00666v1}
(2026).

\bibitem{DKS}
A. Dujella, M. Kazalicki and S. Slijep\v{c}evi\'c, Determinants and
the regularity of Diophantine quadruples, preprint,
\href{https://hexagonmath.org/2612.04473v1}{Hexagon 2612.04473v1}
(19 December 2026), \href{https://arxiv.org/abs/2612.32603}{arXiv:2612.32603}.

\bibitem{Euler}
L. Euler, Miscellanea analytica, Opuscula Analytica
\textbf{1} (1783), 329--344.

\bibitem{Fjellstedt}
L. Fjellstedt, On a class of Diophantine equations of the second
degree in imaginary quadratic fields, Ark. Mat. \textbf{2} (1953),
435--461.

\bibitem{FranusicGaussian}
Z. Franu\v{s}i\'c, On the extensibility of Diophantine triples
$\{k-1,k+1,4k\}$ for Gaussian integers, Glas. Mat. Ser. III
\textbf{43} (2008), no.~2, 265--291.

\bibitem{FranusicPair}
Z. Franu\v{s}i\'c, On the extension of the Diophantine pair
$\{1,3\}$ in $\Z[\sqrt{d}]$, J. Integer Seq. \textbf{13} (2010),
Article 10.9.6.

\bibitem{FranusicKreso}
Z. Franu\v{s}i\'c and D. Kreso, Nonextensibility of the pair
$\{1,3\}$ to a Diophantine quintuple in $\Z[\sqrt{-2}]$,
J. Comb. Number Theory \textbf{3} (2011), no.~3, 1--15.

\bibitem{FranusicPejkovic}
Z. Franu\v{s}i\'c and T. Pejkovi\'c, A uniform bound of five for
Diophantine tuples in imaginary quadratic integer rings, preprint,
15 October 2026,
\href{https://github.com/tomislav-math/diophantine-tuples-bound-five}
{project page}.

\bibitem{FranusicSoldo}
Z. Franu\v{s}i\'c and I. Soldo, The problem of Diophantus for
integers of $\Q(\sqrt{-3})$, Rad Hrvat. Akad. Znan. Umjet.
Mat. Znan. \textbf{18} (2014), 15--25.

\bibitem{Gibbs}
P. Gibbs, Diophantine quintuples over quadratic rings, preprint,
\href{https://vixra.org/abs/1802.0176}{viXra:1802.0176v1} (2018).

\bibitem{HeFive}
B. He, Nonexistence of $D(\pm1)$-quintuples in imaginary quadratic
integer rings, preprint,
\href{https://hexagonmath.org/2612.06167v1}{Hexagon 2612.06167v1}
(2026).

\bibitem{HeTensor}
B. He, The regularity of Diophantine quadruples via arithmetic tensor
geometry, preprint,
\href{https://hexagonmath.org/2612.03628v1}{Hexagon 2612.03628v1}
(17 December 2026).

\bibitem{HT}
B. He and A. Togb\'e, There are only finitely many irregular
Diophantine quadruples, preprint,
\href{https://arxiv.org/abs/2610.18912}{arXiv:2610.18912} (2026).

\bibitem{HeTAMS}
B. He, A. Togb\'e and V. Ziegler, There is no Diophantine quintuple,
Trans. Amer. Math. Soc. \textbf{371} (2019), no.~9, 6665--6709.

\bibitem{JadrijevicZiegler}
B. Jadrijevi\'c and V. Ziegler, A system of relative Pellian equations
and a related family of relative Thue equations, Int. J. Number Theory
\textbf{2} (2006), no.~4, 569--590.

\end{thebibliography}
\end{document}